\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={What a second causal layer can read},
pdfsubject={Storage and online regret for one repeated update}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\T}{\mathsf T}

\newcommand{\row}{\mathrm{row}}

\newcommand{\ud}{\mathrm{d}}

\newcommand{\cost}{\mathsf B}
\begin{document}

\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries What a second causal layer can read\par}
\vspace{.55em}
{\large Storage and online regret for one repeated update\par}
\vspace{.5em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 2 January 2027}
\end{center}
\begin{abstract}
An analyst chooses a causal network after its input word has been erased. How many bits suffice to answer every such choice? For a fixed alphabet of $m\ge2$ symbols and bounded scores and row norms, we find distinct rates at one, two and three layers. Put $p=m-1$ and $L=\log(1/\eps)$ for absolute error $\eps$. On long histories one layer costs $\Theta(L^m)$ bits. The \emph{logarithm} of the bit cost at two and three layers respectively has order
\[
 L^{p/(2p+1)}\qquad\text{and}\qquad
 \sqrt L/(\log L)^{1/(2p)}.
\]
The lower bounds need only repeated uniform averaging with identical weights and next-symbol loss on genuine words. The upper bounds also cover first derivatives and appended predictions. With separate inputs and labels, cumulative minimax log-loss regret has the same rates with $\log n$ in place of $L$. Counting unordered products of local prefix moments gives the upper bounds. For the converses we encode addresses first by controlled dwell times and then by sparse subsets. The score bound matters. With growing width, inverse-square-root spectral scaling allows two layers to require linear storage at fixed accuracy.
\end{abstract}
\section{The question}

A data owner keeps a short record of a sequence. Later, an analyst chooses an embedding, a causal network and a direction in its parameter space. Can the owner report the loss and its first variation without recovering the sequence? The record must serve every such analyst, even one who chooses a model to expose the particular distinctions the owner discarded.

\smallhead{What a second average sees.}
At row $i$, a position-free first layer sees the current symbol and the endpoint $q_i$ of the prefix-frequency path. A second uniform average can integrate nonlinear functions of earlier endpoints $q_u$ over $u\le i$. Two paths reaching the same $q_i$ can have spent very different amounts of time along the way. This is an iterated causal average, sensitive to dwell times. The distinction already occurs with $Q=0$ and the very same update applied twice. The change in rates requires no learned routing of queries to keys. This complements work on induction heads and Markov prediction \cite{elhage,edel,ek}.

\smallhead{Where the two-layer exponent comes from.}
Write $p=m-1$. On a block of relative length $\delta$, a moment of local variation of degree $j-1$ contributes at scale $\delta^j$. There are order $j^{p-1}$ such variables. Their products commute, so counting them by total cost $K$ leads to a partition estimate. Balancing precision against the number of blocks and products gives
\[
 K\log(1/\delta)\asymp L,\qquad
 \log(1/\delta)\asymp K^{p/(p+1)}.
\]
In the reverse direction we need $s$ independent coordinates to select among $2^s$ addresses. A grid on the simplex needs degree $k\asymp s^{1/p}$ per axis. Resolving a region of radius $e^{-O(s)}$ costs $O(ks)$ in log precision. Composing with an outer polynomial of degree of order $s$ costs $O(ks^2)$. Thus both the partition count and the cost of composing two tests lead to $s\asymp L^{p/(2p+1)}$. Achieving this on actual words requires independent control of the transitions at times when the histogram returns to the same point.

\smallhead{How close is two to unrestricted depth?}
The exponent $p/(2p+1)$ approaches $1/2$ as the fixed alphabet grows. Constants and thresholds depend on $m$, so this limit gives no uniform comparison at a large vocabulary and finite precision. For every fixed alphabet the third layer gains a further asymptotic factor on the log scale. A second multiset count still saves a power of $\log L$ compared with the unrestricted-depth rate in \cite{previous}. To attain that saving in the converse we write one sparse subset per marker. A product over its occupied coordinates selects the entire subset.

\smallhead{What the comparison measures.}
The record concerns later queries at a requested accuracy. Supervised prediction concerns excess cumulative loss against the best fixed model after seeing the data. The two rates coincide here by separate proofs. Section~\ref{sec:pred} tests a different prediction question at ordinary loss scales. There a two-symbol adaptive predictor beats our four-coordinate reader on the original shifted words. A second experiment isolates exactly which kinds of context access change that outcome.

\section{Experiment and results}\label{sec:model}
Let $n\ge1$ be a public horizon. A word $x_1,\ldots,x_{n+1}\in[m]$ supplies the examples $(x_i,y_i)$, $y_i=x_{i+1}$, $1\le i\le n$. Set $p=m-1$. Write $q_i$ for the empirical frequencies of symbols $1,\ldots,p$ through row $i$. We freely append the last coordinate $1-\sum_{c\le p}q_{ic}$ when using a full probability vector.

The initial state is the lookup $z_i=e_{x_i}\in\R^w$. A layer replaces all states simultaneously by
\begin{align}
 s_{iu}&=z_i^\T Qz_u,\qquad H_i=\frac{\sum_{u\le i}\exp(s_{iu})Dz_u}{\sum_{u\le i}\exp(s_{iu})},\label{eq:head}\\
 z_i^+&=z_i+h\tanh(Bz_i+C H_i+b).\label{eq:update}
\end{align}
There is one head and $\tanh$ acts coordinatewise. Steps $h\ge0$ sum to at most $T>0$. Each lookup coordinate and bias has magnitude at most $M_0\ge1$. The absolute sum of all entries of $Q$ is at most $M_0$. For every other linear operator, including readouts, the maximum absolute row sum is at most $M_0$. The layers may differ. There are no positions or index-dependent parameters. Constants below may depend on $m,T,M_0$.

A scalar question is a historical mean of a linear readout, or the mean cross entropy for a matrix $U$ with $m$ rows on the final states,
\begin{equation}\label{eq:loss}
 \mathcal L=\frac1n\sum_{i=1}^n
  \left(\log\sum_{c=1}^m \exp((Uz_i)_c)-(Uz_i)_{y_i}\right).
\end{equation}
One may also append any finite input string after $x_n$ and evaluate a scalar linear readout at any appended row. Historical labels stay fixed. First directional derivatives of any of these questions are included. All parameter blocks in a direction obey their corresponding norm bounds with $1$ in place of $M_0$. Steps are fixed. Tied parameters vary together when differentiated as such.

Let $\cost_J(n,\eps;W)$ be the least number of bits in a common record that supports every question with at most $J$ layers and $w\le W$. We allow $W=\infty$ meaning every finite width. The record is set before any question is chosen. For each word, with probability at least $2/3$ all answers must be accurate to absolute error $\eps$ simultaneously. Random tapes may be shared. Computation and temporary space are unrestricted. This is a fixed-length message problem. A deterministic encoding suffices for each upper bound. All logarithms are natural unless bits are specified.

\begin{theorem}[One and two layers]\label{th:main}
Write $L=\log(1/\eps)$ and $a=p/(2p+1)$. For sufficiently large $L$ and all $n$, with positive constants independent of $n,L$,
\begin{align}
 c\min\{L,\log(2n)\}^{p+1}
 &\le\cost_1(n,\eps;\infty)\le C\min\{n,L^{p+1}\},\label{eq:one}\\
 \log(1+\cost_2(n,\eps;\infty))
 &=\Theta\left(\min\{\log(2n),L^a\}\right).\label{eq:two}
\end{align}
The lower bounds hold for the loss alone and separately for its directional derivatives alone. They use $Q=0$ and width at most $C$ in \eqref{eq:one}, and at most $C\min\{\log(2n),L^a\}$ in \eqref{eq:two}. In the latter case the two layers have identical parameters and steps.
\end{theorem}

For $n\ge\eps^{-\eta}$, with any fixed $\eta>0$, the one-layer rate is $\Theta_\eta(L^m)$. The second rate is sharp on the logarithm of the message length. Section~\ref{sec:shortbinary} strengthens the lower bound to $c\min(n,L^2)$ on every alphabet, giving $\Theta(\min(n,L^2))$ at all horizons for binary words. For larger alphabets Proposition~\ref{pr:rays} leaves at most a factor $O_m(\log^m(2+L))$ between the one-layer bounds uniformly in the horizon.

\begin{theorem}[Width]\label{th:width}
For sufficiently large $L$, all $n\ge1$ and finite $W\ge1$,
\begin{equation}\label{eq:upwidth}
 \log(1+\cost_2(n,\eps;W))\le C\min\{\log(2n),L^a,W\log(2+L/W)\}.
\end{equation}
For integers $s,\ell\ge1$ one has
\begin{equation}\label{eq:lw}
 \log(1+\cost_2(n,\eps;W))\ge c s\log(1+\ell)
\end{equation}
whenever $W\ge Cs$, $\log n\ge Cs\ell$ and $L\ge C s^{2+1/p}\ell\log(1+\ell)$. The lower bound uses the same restrictions as in Theorem~\ref{th:main}.
\end{theorem}

\begin{corollary}\label{co:width}
Fix $\eta>0$ and $n\ge\eps^{-\eta}$. For $W$ above a sufficiently large constant and $0<\xi<a$ fixed,
\[
 \log(1+\cost_2)=
 \begin{cases}
  \Theta_{\eta,\xi}(W\log L),& W\le L^{a-\xi},\\
  \Theta_\eta(L^a),& W\ge L^a.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Take $s$ a small constant times $\min(W,L^a)$, rounded down, and $\ell=\lfloor\sqrt{L/(C s^{2+1/p})}\rfloor$. Decrease the constant in $s$ so the square root is at least two. Then $s\ell=O(\sqrt L)$ and increasing $C$ ensures the precision condition. Below the stated power threshold $\log(1+\ell)=\Omega_\xi(\log L)$. Above it $\ell\ge1$ suffices.
\end{proof}
The estimates need not match throughout the intervening band. At constant width the second layer can still change which observations matter to a predictor. It cannot force a superpolynomial dependence on $L$ in this model.

\smallhead{Reading the rates.}
Let $X=\log n$ and $F(t)=\sqrt t/(\log t)^{1/(2p)}$ at large $t$. The table assumes $n\ge\eps^{-\eta}$ for storage. It displays logarithms of one plus each cost. In the online column $\mathcal R$ denotes cumulative supervised log-loss regret (Section~\ref{sec:online}). Widths are sufficient for the storage lower bound. In the narrow row $C\le W\le L^{a-\xi}$ and the online upper bound is for the same width cap. Other fixed depths in the table allow arbitrary finite width.
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Depth & $\log(1+\cost)$ & $\log(1+\mathcal R)$ & Storage width\\
\midrule
One & $m\log L+O(1)$ & $m\log X+O(1)$ & $O_m(1)$\\
Two, narrow & $\Theta(W\log L)$ & $O(\log(2+W^2 X))$ & $W$\\
Two & $\Theta(L^a)$ & $\Theta(X^a)$ & $O_m(L^a)$\\
Three & $\Theta(F(L))$ & $\Theta(F(X))$ & $O_m((F(L)/\log L)^4)$\\
Unrestricted \cite{previous} & $\Theta(\sqrt L)$ & open here & allowed to grow\\
\bottomrule
\end{tabular}
\end{center}
The three-layer results are proved in Proposition~\ref{pr:threeupper}, Theorem~\ref{th:three} and Section~\ref{sec:threeonline}. The online constructions can use more width. At two layers with $s\asymp X^a$ the storage test for one distinction uses $O_m(s)$ channels, while realizing many simultaneous online distinctions here takes at most $O_m(s2^s)$. No lower bound on the width of that realization is asserted.

\subsection{How the score budget changes the answer}\label{sec:score}

The entry sum is a convenient sufficient condition. The exact score bound on the real unit cube is the following norm, which never exceeds that sum
\[
 \|Q\|_{\infty\to1}
 =\max_{\|u\|_\infty,\|v\|_\infty\le1}|u^\T Qv|.
\]
It controls $\|Q^\T u\|_1$ and $\|Qv\|_1$ on those cubes. The main bounds remain valid if this norm replaces the entry sum throughout, including for parameter directions. For complex state arguments a factor four suffices by separating real and imaginary parts. In particular $\|Q\|_{2\to2}\le M_0/w$ is sufficient by Cauchy--Schwarz. Section~\ref{sec:analytic} gives the series argument for this extension.

\begin{proposition}[Reading one pair with a scaled score]\label{pr:score}
Replace the entry bound on $Q$ by both $\|Q\|_{\row}\le1$ (maximum absolute row sum) and $\|Q\|_{2\to2}\le w^{-\gamma}$, with fixed $0\le\gamma<1$. For all sufficiently small \emph{constant} absolute errors the two-layer record requires $\Theta(n)$ bits, already for scalar values at a single appended symbol. The lower bound uses identical layers and width $O_\gamma((n^2\log(2n))^{1/(1-\gamma)})$.
\end{proposition}
\begin{proof}
Let $J_0=\lfloor n/4\rfloor$, $K_0=n-2J_0$. Start with $K_0$ twos and follow with $J_0$ pairs. Each pair is $12$ or $21$. Fix the early pairs and vary the last half independently. Append one symbol $1$. The frequency of ones at the end of pair $j$ is $t_j=j/(K_0+2j)$, regardless of the choice. Its last symbol encodes one bit.

Fix a late $j$. At every other row, the frequency $q$ differs from $t_j$ by at least $c/n$. At another endpoint the numerator of the cross-multiplied difference is a nonzero multiple of $K_0$. At the first row of pair $l$, write $q=(l-\zeta)/(K_0+2l-1)$ with $\zeta=0$ or $1$. The numerator is
\[
 (l-j-\zeta)K_0+j(1-2\zeta),
\]
of magnitude at least $\min(j,K_0-j)$. The initial run has zero frequency and the appended row exceeds $t_{J_0}$ by $(n-J_0)/(n(n+1))$.

Use $w=3N+2$ coordinates. A bank $U$ of $N$ ones and an indicator of symbol $1$ remain static. Two banks $V_+,V_-$ of $N$ zeros and one zero output read the average of that indicator, with biases $-t_j\pm a_0$ and $0$ respectively, where $a_0=1/4$. Set $B=0$, $D=I$, $h=\min(1,T/2)$, and use the rank-one matrix
\[
 Q=\frac{1}{2w^\gamma}\,
 \frac{\ind_U}{\sqrt N}
 \frac{(\ind_{V_+}-\ind_{V_-})^\T}{\sqrt{2N}} .
\]
Both matrix bounds hold. The first step has zero scores. At the next step each source has score
\[
 \frac{hN}{2\sqrt2\,w^\gamma}
 \left[\tanh(q-t_j+a_0)-\tanh(q-t_j-a_0)\right].
\]
At offset $u=q-t_j$ the bracket is $2\sinh(2a_0)/(\cosh(2u)+\cosh(2a_0))$. Its drop from the maximum is at least $c u^2$ for $|u|\le1$. Thus $w^{1-\gamma}\ge C n^2\log(2n)$ makes the selected endpoint carry at least $.99$ of the appended row's attention. The first output contribution is common. The second separates the two possible indicator values by at least $h(\tanh(.99)-\tanh(.01))$. Since a record must answer every choice of $j$, the counting argument for simultaneous success gives $\Omega(n)$ bits. The full word suffices.
\end{proof}

This includes the $1/\sqrt w$ spectral scaling with coordinate-bounded states. The example uses repeated coordinates, polynomially growing width and a post hoc query. The minimum width at which this effect appears remains open. In a finite check with $h=1$ and $\gamma\in\{0,1/2\}$, the least appended output gap was $.76130$ to five decimal places. The large banks were evaluated using their symmetry. Some nominal widths exceeded $10^{19}$. The score peak plays the role of a selective query in streaming attention \cite{chen,liberty}. Here both the locations and the scores are generated from binary inputs without positions.

\begin{corollary}[Historical questions under scaled scores]\label{co:score}
Proposition~\ref{pr:score} holds also for the historical mean loss alone, and separately for its directional derivative alone.
\end{corollary}
\begin{proof}
Take $J_0=\lfloor n/16\rfloor$, $K_0=n-4J_0$ and pad after the pairs with $2J_0$ ones, plus a final response $1$. All padding frequencies are at least that of the first added one, so the same isolation works at every query from the chosen endpoint onwards. For two words choose their first differing pair $j\ge\lceil J_0/2\rceil$, and call the word ending this pair in a one $+$. From row $K_0+2j$ through row $n$, a suffix of length $S=4J_0-2j+1$, the frequencies differ by at most $1/K_0$. Hence the outputs obey $0\le z_i^\pm\le2h$ and, for large $n$,
\[
 z_i^+-z_i^-\ge h\{\tanh(.99)-\tanh(.01)-1/K_0\}\ge .73 h .
\]
Use logit zero for class one and $g z_i$ for all other classes. At $g=1$ the loss is $\log(1+(m-1)e^{z_i})-c_i z_i$ with $c_i=\ind_{\{y_i\ne1\}}$. At $g=0$ its derivative is $((m-1)/m-c_i)z_i$. The label-independent parts have slope at least $1/2$ on $z_i\ge0$.

In the suffix $\sum_i c_i^+=J_0-j\le S/6$. Thus either gap, summed on the suffix, is at least $(.365-1/3)hS$. Before the endpoint all terms agree except at most two, costing $O(h)$ in the difference. Division by $n$ leaves a positive constant. The direction changes one coefficient per nonzero readout row. The same counting argument applies. Across 35,158 word pairs per scaling in the accompanying finite check, the smallest loss and derivative gaps were respectively $.06087$ and $.04876$ for $h=1$, considering $m\in\{2,3,5\}$.
\end{proof}

\section{Analytic control and the one-layer upper bound}\label{sec:analytic}

We give details of uniformity, since applying a bound separately to the coordinates and summing them can introduce an invalid width factor. In the upper bounds we enlarge the real parameter bounds to $M_0+1$.

\begin{lemma}[Analytic estimates]\label{le:analytic}
For up to two layers the following estimates hold uniformly in width and horizon.
\begin{enumerate}
\item States in sup norm, scalar answers and their first two derivatives along an admissible line of parameters are bounded by a constant on the original class.
\item A value record accurate to $c_0\eps^2$ on the enlarged class suffices for the stated precision on values and derivatives when $c_0$ is small.
\item The first state after an update is $Z_x(q)$, where
\begin{equation}\label{eq:Z}
 Z_x(q)=e_x+h\tanh\left(b_x+
 \frac{\sum_c r_{xc}q_c v_c}{\sum_c r_{xc}q_c}\right),\quad
 b_x=Be_x+b,\quad v_c=CD e_c,\quad r_{xc}=\exp(e_x^\T Qe_c).
\end{equation}
There is a fixed radius $\rho>0$ around every real simplex point where the sum of absolute Taylor coefficients times $\rho^{\text{degree}}$ is bounded per coordinate. This holds also for one-layer scalar losses and the pair of functions
\begin{equation}\label{eq:pair}
 \exp(Z_x(q)^\T Q' Z_c(q'))\,(1,D'Z_c(q'))
\end{equation}
in two independent sets of local variables, with second-layer operators $Q',D'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The real state bound is $M_0+1+T$. Dividing both attention sums by the row length puts denominators in a fixed compact positive interval. Small complex coordinate perturbations of the inputs and small complex parameter perturbations in the specified norms change scores by $O(r)$ for perturbation size $r$. All subsequent operations have this property over two updates. Each linear map uses its row bound, the score uses the cube bound of Section~\ref{sec:score}, and a prefix average has norm one. Scalar analytic functions $\tanh,\exp$, reciprocal and the branch of the logarithm real on the positive axis admit a common neighborhood of their respective compact real ranges of arguments. The number of output classes is fixed. This proves the first assertion by Cauchy's estimate on a complex parameter line. A centered difference at displacement $t=c_1\eps$ incurs error $O(t)+c_0\eps^2/t$, which proves the second.

Collecting equal symbol contributions gives \eqref{eq:Z}. For vector series take the sum of the sup norms of the coefficient vectors weighted by $\rho^{|\alpha|}$. In particular the maximum over coordinates is \emph{inside} the sum. Cauchy multiplication bounds bilinear scores in this norm by the product of the series norms times $4\|Q\|_{\infty\to1}$. The linear maps use their row norms. For coordinatewise scalar gates, Taylor coefficients at different constant terms admit the same geometric majorant by Cauchy's formula on a common disk radius. A scalar function analytic and bounded on a fixed disk about a real constant can be applied by its Taylor series whenever the positive-degree part of the argument has norm below half the disk radius. The resulting positive-degree part has norm at most a constant times that of the input perturbation. Starting with $O_m(\rho)$ and choosing $\rho$ small proves all the stated bounds.
\end{proof}

\smallhead{One layer.}
Partition the simplex into a constant number of cells, choosing a center $q_*$ in each so that $\nm{q-q_*}_\infty\le\rho/4$. Store the normalized sums over each cell and tag $(x_i,y_i)$ of
\[
 ((q_i-q_*)/\rho)^\alpha,\qquad |\alpha|\le C L.
\]
Here and below a vector power denotes a product of coordinate powers. The series tail is $O(4^{-C L})$. The sum of the absolute scaled coefficients is bounded, so rounding each stored value to a mesh $\exp(-C' L)$ costs $O(L)$ bits and suffices. Store also the terminal frequency to this precision, using a simplex net. It determines the first-layer state on every suffix to the required accuracy since old frequencies enter through a convex weight. This uses $O(L^{p+1})$ bits. Storing the word directly always costs $O_m(n)$ bits.

\section{A record made of local moments}\label{sec:upper}
\smallhead{Proof plan.}Cut the word into geometrically growing blocks. Contract the completed blocks against their stored moments, and integrate the active block up to the query. Count products by their cost to choose a block size.

\subsection{Dividing a history without paying for its length}
Choose a small $\delta<1/4$ and $\tau=\exp(-C_0 L)$. Replace the first $P_0=\lfloor\tau n\rfloor$ inputs by one public symbol, using the resulting shifted response word. The effect on a history mean and on any appended answer is $O(\sqrt\tau)$. Indeed if $d_i$ bounds a state change at row $i$, the next layer obeys
\[
 d_i^+\le C\left(d_i+i^{-1}\sum_{u\le i}d_u\right)
\]
by the bounded scores, the Lipschitz estimate on their exponentials and the lower bound for averaged denominators. Initially $d_i\le C\sqrt{P_0/i}$. This envelope is preserved up to constants since $\sum_{u\le i}u^{-1/2}\le2\sqrt i$. The changed labels cost another $O(\tau)$ in the mean. The replacement run has one state per layer and a known multiplicity. Store a boundary response separately if necessary.

After this run store individual rows through $P\ge\lceil1/\delta\rceil$, or to the end if earlier. Then use blocks with $\lfloor\delta P\rfloor$ rows, shortened at the end, where $P$ is the number of inputs already covered. There are $O(\delta^{-1}(1+L))$ pieces. Indeed $P$ increases by a factor at least $1+\delta/2$ except at the last block, and the ratio of $n$ to the first positive starting length is at most $2/\tau$. All lengths are public.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.85cm,font=\small]
\foreach \a/\b in {0/.8,.8/1.9,1.9/3.35,3.35/5.25,5.25/7.7}{
\filldraw[fill=navy!10,draw=white,line width=1.3pt] (\a,0) rectangle (\b,.52);}
\filldraw[fill=pine!19,draw=pine] (7.7,0) rectangle (11,.52);
\fill[pine!58] (7.7,0) rectangle (9.7,.52);
\draw[navy,->] (0,0)--(11.7,0);
\node[navy] at (3.8,.97) {completed blocks};
\node[pine] at (9.35,.97) {active block};
\draw[clay,very thick] (9.7,-.1)--(9.7,.62);
\node[clay,below] at (9.7,0) {$i$};
\node[navy,below] at (7.7,0) {$P$};
\node[navy,below] at (11,0) {$P+b$};
\draw[navy,->] (3.4,-.15)--(3.4,-.88);
\draw[pine,->] (8.65,-.15)--(8.65,-.88);
\node[navy,align=center] at (3.4,-1.5) {Contract stored source moments\\to leave a series in the query.};
\node[pine,align=center] at (8.8,-1.5) {Sum through $i$ to form\\the local $Y_{c,\alpha}(i)$.};
\end{tikzpicture}
\caption{Two contributions to one query. The active block has $b=\lfloor\delta P\rfloor$ rows before any end truncation. Its pale part cannot yet contribute. Widths are schematic.}
\end{figure}

\subsection{Variables and costs}
In a block $I$ of length $b$ take a simplex center $q_*$ within $\eta=\exp(-C_1 L)$ of $q_P$, selected from a fixed net. Take $\eta\le\delta$. The displacement $u_i=q_i-q_*$ has sup norm at most $2\delta$. Along with its $p$ coordinates, use the variables
\begin{equation}\label{eq:Y}
 Y_{c,\alpha}(i)=\frac1P\sum_{\substack{v\in I,\ v\le i\\x_v=c}}u_v^\alpha,
 \qquad c\in[m],\qquad \alpha\in\mathbb N_0^p.
\end{equation}
Assign each $u$ coordinate cost one and $Y_{c,\alpha}$ cost $1+|\alpha|$. Costs add under products. A cost-$j$ product has magnitude at most $(2\delta)^j$. Fix a small radius $r>0$ independent of $\delta$ and a cutoff $K$. Store $q_*$ and, for every product $A$ of cost $j\le K$ including the unit, the numbers
\begin{equation}\label{eq:record}
 \frac1b\sum_{i\in I}\ind_{\{(x_i,y_i)=(x,y)\}} A(i)/r^j
\end{equation}
rounded to mesh $\eta$. Store the terminal frequency of the modified word as above. Take $2\delta<r/2$.

\begin{lemma}[Evaluation]\label{le:local}
The record gives two-layer values to error
\[
 C\left(\sqrt\tau+\eta+(2\delta/r)^{K+1}\right)
\]
simultaneously over the enlarged class.
\end{lemma}
\begin{proof}
Fix a query tag and a block. Use a series norm equal to the sum of absolute coefficients times $r^{\rm cost}$, summing the sup norms of coefficient vectors with the same weights. All series below have finitely many monomials at each cost. We first analyze exact coefficients.

Divide both sums for layer two by $P$. The contribution before the block is a probability average of \eqref{eq:pair}, where $q=q_*+u$ is variable and $q'$ is an actual earlier frequency. The constant denominator is bounded below, the whole norm is bounded and the positive-cost part is $O(r)$ by Lemma~\ref{le:analytic}, on reducing $r$. For the within-block terms expand \eqref{eq:pair} about $(q_*,q_*)$ and apply
\[
 u^\beta (u')^\alpha\ \mapsto\ u^\beta Y_{c,\alpha}.
\]
This sums the local sources exactly including the self term. The norm is at most $Cmr$, owing to the extra unit of cost. Thus the full denominator still has a real constant bounded below and a small nonconstant part. Division, the update and the scalar response preserve the bounded norm by the series argument above. Evaluating terms through cost $K$ and averaging with \eqref{eq:record} incurs $O((2\delta/r)^{K+1}+\eta)$ error.

For clarity, the earlier average used for those coefficients is also recoverable. For each completed block use its own stored center in the second argument of \eqref{eq:pair}. Expand the source to ordinary degree $K$, leaving the query as a series. The pure $u'$ moments in \eqref{eq:record} give the resulting source contraction by summing over labels. The error in the query series norm is $O((2\delta/r)^{K+1}+\eta)$ by the joint norm bound. Combine completed blocks with their true mass divided by $P$. Their weights sum to at most one. The exact initial pieces can be evaluated directly. In the normed algebra, inversion is locally Lipschitz here by the difference of inverses identity, and the remaining scalar operations are locally Lipschitz by their absolutely convergent series on a larger disk. Hence the coefficients of the answer incur the same order of total weighted error. No earlier second-layer approximation feeds into this calculation.

For an appended query, compute first-layer states of the new rows using the stored terminal frequency. Their errors are $O(\eta)$ uniformly. The historical part of the second attention sum uses exactly the completed-block contraction above at the new query. After division by total prefix length, errors from old and new source averages are again bounded by convex weights. Adding the replacement error proves the claim.
\end{proof}

\subsection{Counting the record}
There are $g_j=m\binom{j+p-2}{p-1}+p\ind_{\{j=1\}}$ generators of cost $j\ge1$. The number $N_K$ of products through cost $K$ satisfies, for $0<t\le1$,
\begin{align*}
 \log N_K&\le Kt+\log\prod_{j\ge1}(1-e^{-tj})^{-g_j}\\
 &\le Kt+C\sum_{d\ge1}d^{-1}\sum_{j\ge1}j^{p-1}e^{-tdj}
 \le Kt+C' t^{-p}.
\end{align*}
The inner sum is $O((td)^{-p})$ by comparison with the gamma integral for $td\le1$ and exponential decay otherwise. Taking $t=K^{-1/(p+1)}$ gives $\log N_K=O(K^{p/(p+1)})$. Choose
\[
 K=\lceil L^{(p+1)/(2p+1)}\rceil,\qquad
 \delta=(r/8)\exp(-C_2 L^{p/(2p+1)}).
\]
With sufficiently large fixed constants all errors are small enough for Lemma~\ref{le:analytic}. At $O(L)$ bits per entry and $O((1+L)/\delta)$ blocks, we obtain the upper bound in \eqref{eq:two}, also using the option of sending the word.

\subsection{A third layer and the cost of unordered products}\label{sec:threeupper}

Corollary~5 of \cite{previous} gives a qualitative separation for every fixed depth. Here we compute the saving at three layers. The next layer has many more variables. Repeated copies of a variable contribute a multiplicity. Counting ordered lists would overestimate the cost. For fixed $m$, the third layer still lies strictly below the unrestricted-depth rate $\sqrt L$ for the logarithm of storage on long histories \cite{previous}.

\begin{proposition}[A third layer]\label{pr:threeupper}
For all sufficiently large $L$, uniformly in $n$,
\[
 \log(1+\cost_3(n,\eps;\infty))
 \le C\min\left\{\log(2n),\frac{\sqrt L}{(\log L)^{1/(2p)}}\right\}.
\]
\end{proposition}
\begin{proof}
Keep the variables of Section~\ref{sec:upper}. For each of their products $A$ of cost $j$, including the unit, add
\[
 Z_{c,A}(i)=P^{-1}\sum_{\substack{v\in I,\ v\le i\\x_v=c}} A(v)
 \quad\text{of cost }j+1 .
\]
Store \eqref{eq:record} for products of all these variables through cost $K$. Their magnitude at cost $j$ is at most $(2\delta)^j$.

Here are details of the extra evaluation step. Use independent copies of the weighted series algebra for the two second-layer states in a third-layer pair. These states have bounded norm and positive-cost norm $O(r)$ by the proof of Lemma~\ref{le:local}, taking $r$ smaller if necessary. The same holds for the pair by the vector-series score bound and the analytic estimates. Within the current block, replace a source product $A$ by $Z_{c,A}$ and keep the query factor. This costs a norm factor at most $mr$. The constant denominator comes entirely from earlier sources and is bounded below. For a completed block contract each source monomial by its stored average, summing over labels. Put $E=\eta+(2\delta/r)^{K+1}$. The omitted source tail costs $O(E)$ in query norm by the pair norm bound. Rounding and the errors of the two second-layer series also cost $O(E)$ by absolute summation and local Lipschitz continuity. Indeed the proof of Lemma~\ref{le:local} gives this accuracy in weighted norm for the retained coefficients. Truncate the two copies separately. Discarded query costs cannot return under products, and current-block rooting increases source cost by one. Earlier block weights sum to at most one. Division, update and final averaging therefore cost $O(E)$ in error. Appended rows use the same completed-block rule and convex weights for the new sources. The initial replacement and the two parameter-line derivative bounds extend unchanged to three steps, by one extra application of the same estimates. The resulting value error is $O(\sqrt\tau+E)$ on the enlarged class.

Let $F(t)=\prod_{j\ge1}(1-e^{-tj})^{-g_j}$ with $g_j$ as above. This sums $e^{-t\,{\rm cost}}$ over the old products. For $0<t\le1$ we proved $\log F(t)\le C_0t^{-p}$. Counting even repeated definitions of a variable as distinct, the number $N'_K$ of new products through cost $K$ satisfies
\[
 \log N'_K\le Kt+\log F(t)+m\sum_{d\ge1}\frac{e^{-dt}}d F(dt)
 \le Kt+C_0t^{-p}+m e^{C_0t^{-p}}\log\frac1{1-e^{-t}} .
\]
This uses the multiset generating function once more. Taking $t=(4C_0/\log K)^{1/p}$ gives $\log N'_K=O(K/(\log K)^{1/p})$. Choose
\[
 K=\left\lceil\sqrt L(\log L)^{1/(2p)}\right\rceil,\quad
 \delta=(r/8)e^{-3L/K},\quad \tau=e^{-8L},\quad\eta=e^{-4L}.
\]
Then the value error is $O(e^{-3L})$, sufficient also for derivatives. The logarithm of the bit count is $O(L/K+\log N'_K+\log L)$. Sending the word gives the other bound.
\end{proof}

\section{An upper bound exploiting width}\label{sec:Wup}
\smallhead{Proof plan.}Keep the query vector as a variable instead of expanding the prefix path. Interpolate first in the histogram and then in the attention output. A cover in the dual norm controls the cost of recording the remaining functions.

We give a second encoding. A net on every matrix entry at accuracy $\eps$ counts quadratically many parameters. The useful intermediate is the average of the first-layer states \emph{before} applying the second value map.

Pad to width $W$ by zero coordinates. Let $\theta$ collect the entries $e_x,b_x,r_{xc},v_c,h$ in \eqref{eq:Z}. They have dimension $O_m(W)$ and lie in fixed real intervals, with $r_{xc}$ bounded away from zero. Allow them to vary independently in this box. Define
\begin{equation}\label{eq:F}
 F_i(\theta,\alpha)=
 \frac{\sum_{v\le i}\exp(\alpha^\T Z_{x_v}(q_v))Z_{x_v}(q_v)}
 {\sum_{v\le i}\exp(\alpha^\T Z_{x_v}(q_v))}.
\end{equation}
For a real query $q$ and tag $(x,y)$, the scalar answer at row $i$ is
\[
 G_{x,y}\big(q,F_i(\theta,(Q')^\T Z_x(q))\big)\big|_{q=q_i}.
\]
Here $G$ includes $D'$, the second update and readout, with all network parameters left implicit. All history dependence inside $G$ is through the indicated inputs and tag. The $\ell_1$ norm of $\alpha=(Q')^\T Z_x(q)$ is bounded independently of $W$. The function $F_i$ extends analytically with bounded sup norm on a fixed complex neighborhood of its real domain in
\[
 \max\{\nm{\Delta\theta}_\infty,\nm{\Delta\alpha}_1\}.
\]
This follows from the uniform bound on the change in each score, as in Lemma~\ref{le:analytic}. The same reasoning applies to the normalized numerator and denominator separately. The function $G$ is bounded analytic for $q$ near the simplex and its vector argument in a fixed complex sup-norm neighborhood of a real box $[-A,A]^W$ containing all real values of $F_i$. These neighborhoods may shrink throughout by fixed factors.

\smallhead{Step 1. Remove the row-dependent query.}
On each of a fixed number of small cells interpolate the \emph{whole} scalar response as a function of the free variable $q$, holding the sources $q_v$ fixed even when $v=i$. Tensor interpolation of order $d=C L$ per coordinate incurs error $e^{-c d}$ with weight sum at most $e^{O(d)}$. Use equally spaced nodes on a small enclosing cube. In one dimension on $[0,1]$ the sum of absolute cardinal polynomials is bounded by $2^d d^d/d!\le(2e)^d$. The product weight sum is at most $(2e)^{pd}$. On a sufficiently small cube Taylor truncation error is smaller than this factor's reciprocal times $e^{-d}$, and interpolation is exact on the truncation. A slight extension of the simplex is harmless by uniform analyticity. At each real node the query vector $\alpha$ depends on the node, symbol and parameters alone.

\smallhead{Step 2. Remove the final response.}
At each node expand $G$ in its last argument by tensor Chebyshev polynomials scaled to the box. Uniform analyticity gives a common ellipse parameter $\sigma>1$ in all coordinates. The coefficient for index $\beta$ is bounded by $C2^W\sigma^{-|\beta|}$ by the substitution $t=(z+z^{-1})/2$ and Cauchy's formula in each variable. The tail beyond total degree $d'=C'(L+W)$ is bounded by
\[
 C2^W\sigma^{-d'/2}(1-\sigma^{-1/2})^{-W}.
\]
Take $C'$ large enough to absorb the previous weight sum and precision. Conversion into ordinary powers costs at most $e^{O(d'+W)}$ in absolute coefficient sum, by the three-term recurrence and the number of terms. It remains to store functions
\[
 S_\beta(\theta,\alpha)=n^{-1}\sum_i w_i F_i(\theta,\alpha)^\beta,\qquad |\beta|\le d',
\]
where $w_i$ is the interpolation weight for this node times the cell and tag indicators. These weights are known at encoding time.

\smallhead{Step 3. Store the functions.}
Each $S_\beta$ is analytic and bounded by $e^{O(L+W)}$ on the mixed-norm neighborhood above. Cover its real parameter domain by $C^{O_m(W)}$ balls of a fixed small radius in that norm, centered in the domain. Pack disjoint half-radius balls in a larger constant-radius ball and compare volumes. On each use a Taylor polynomial of total degree $d''=C''(L+W)$. Looking along the complex line from the center to an evaluation point gives a geometric tail by the one-variable Cauchy estimate on a disk of radius at least two. Thus errors can be made $e^{-A'(L+W)}$ for any fixed $A'$, absorbing the preceding factors. Each ordinary coefficient has magnitude at most $e^{O((L+W)\log(2+W))}$ by using an inscribed polydisk of radius $c/W$. The evaluation increments have magnitude at most one. Rounding with $O((L+W)\log(2+W))$ bits per coefficient suffices, including the cost of summing all rounding errors.

Also store the terminal frequencies and the normalized numerator and denominator of \eqref{eq:F} at $i=n$ as functions of the same parameters by Step 3. These suffice for the old part of any appended answer. Frequency rounding controls the new part as before. A fixed number of cases for fewer layers may be added separately. The node count is polynomial in $L$. Both monomial counts are bounded by $\binom{C_3(L+W)}{C_4 W}$ with suitable integer roundings and constants, hence by $\exp(O(W\log(2+L/W)))$. All fixed powers of $L+W$ fit in this estimate too. This proves \eqref{eq:upwidth}.

\section{Three tools for the converse}\label{sec:tools}

\smallhead{Packing.}
If every pair among $N$ words admits a question whose answers differ by more than $2\eps$, the record needs at least $\log_2(2N/3)$ bits. Fix the randomness so at least $2N/3$ words are successful. Two of these cannot share a record. Neither the question nor its parameters need to be the same for different pairs.

\begin{lemma}[Reading coefficients]\label{le:coeff}
Suppose a function is bounded by a fixed constant on a fixed complex polydisk about zero in a fixed number of variables. If a Taylor coefficient of total degree at most $H$ has magnitude at least $e^{-H}$, $H\ge1$, the function has magnitude at least $e^{-CH}$ somewhere on any fixed smaller real cube about zero. Also, for a real symmetric $D$-linear form with a coordinate entry of magnitude $b$, there is a real $\theta$ with $\nm{\theta}_1\le1$ and diagonal evaluation of magnitude at least $e^{-D}b$.
\end{lemma}
\begin{proof}
Shrink and rescale the cube to $[-1,1]^f$. This costs $e^{-O(H)}$ in the coefficient. On $N+1$ equally spaced points of $[-1,1]$, the sum of absolute power coefficient norms of the Lagrange polynomials is at most $2^N N^N/N!\le(2e)^N$. Indeed each numerator has coefficient sum at most $2^N$ and the $j$th denominator has magnitude $(2/N)^N j!(N-j)!$. The product grid costs at most $(2e)^{fN}$. Choose the fixed rescaling so that the analytic radius exceeds $2(2e)^f$. Truncation at degree $N$ per variable then has error at most $C[2(2e)^f]^{-N}$ on the cube. Interpolating the truncation bounds its coefficient by $(2e)^{fN}$ times the maximum of the function plus this error inside the parentheses. Take $N$ a sufficiently large constant times $H$.

For the second claim apply the signed polarization formula on coordinate unit vectors $e_{i_1},\ldots,e_{i_D}$. The signed average of the diagonal polynomial evaluated at $D^{-1}\sum_j \sigma_j e_{i_j}$, multiplied by $\prod_j\sigma_j$ inside the average over independent signs, equals $D!D^{-D}$ times the entry. This proves the bound without a dimension factor.
\end{proof}

Write $\tanh z=\sum_{j\ge0}(-1)^j a_j z^{2j+1}$. The equation $f'=1-f^2$ gives $a_0=1$ and
\[
 (2j+1)a_j=\sum_{i=0}^{j-1}a_i a_{j-1-i}.
\]
By induction $a_j\ge3^{-j}$. We use even $D$ so the coefficient of degree $D+1$ never vanishes.

\subsection{Simulating paths with actual responses}
Set $n_0=\lfloor n/2\rfloor$, $t_0=n_0/n$, and let $\pi$ be uniform on $[m]$. Use $n\ge3$. Take a common balanced word of length $n_0$ with symbol counts within one of $n_0\pi$, and fix the first symbol after this prefix as well. Suppose $q(t)$ on $[t_0,1]$ is an absolutely continuous probability path with $q(t_0)=\pi$ and
\begin{equation}\label{eq:flow}
 u(t)=(tq(t))'=q(t)+tq'(t)
\end{equation}
a probability vector almost everywhere. Let $J(t)$ be a measurable nonnegative matrix with row and column marginals $u(t)$. All probabilities here include the last coordinate.

\begin{lemma}[Balanced flows]\label{le:word}
There is a completion to a word of length $n+1$ such that $\nm{q_i-q(i/n)}_\infty\le C_m n^{-1/2}$ for $i>n_0$. For every tag $(x,y)$, every Lipschitz $f$ and $n_0<j\le n$,
\[
 \left|\frac1n\sum_{i=n_0+1}^j f(i/n)\ind_{\{x_i=x,y_i=y\}}
   -\int_{t_0}^{j/n} f(t)J_{xy}(t)\,\ud t\right|
 \le C_m n^{-1/2}(\nm f_\infty+\operatorname{Lip} f).
\]
The word is independent of the test. The estimate is independent of the number of path segments.
\end{lemma}
\begin{proof}
Partition the last rows into chunks of at most $\lceil\sqrt n\rceil$ consecutive indices and use $O(\sqrt n)$ chunks. For a chunk take $n$ times the integral of $J$ over its corresponding time interval. This balanced flow has total mass equal to the chunk length. Decompose it into at most $m^2$ weighted directed simple cycles by subtracting a minimum remaining edge weight on a cycle until none remains. Round each cycle multiplicity down, run its copies consecutively and pad the missing $O_m(1)$ steps by loops. Use the list of starting vertices as the chunk symbols. Concatenation changes at most one outgoing edge per run of copies, including at a chunk boundary. The prescribed first symbol and any choice of last response cost $O(1)$ more changes. Counts on a full chunk therefore differ by $O_m(1)$ per tag. Replace $f$ by its value at the chunk start and bound a possible partial chunk trivially. This yields the estimate. Sum over the response coordinate and use \eqref{eq:flow} and the balanced prefix to obtain the frequency bound.
\end{proof}

By default use $J=uu^\T$. Whenever a path is constant and interior we may instead use
\begin{equation}\label{eq:couple}
 J=uu^\T+\nu(e_1-e_2)(e_1-e_2)^\T
\end{equation}
for sufficiently small signed $\nu$, with coordinate basis vectors in this formula. For the tag function
\[
 b(x,y)=\ind_{\{x=1\}}(1/m-\ind_{\{y=1\}}),
\]
the expectation changes by exactly $-\nu$. The prefix path is unchanged. This is the source of independent label information even though the shifted labels are compulsory.

\section{Many distinguishable words with one layer}\label{sec:one}

Take $k=2^r$ with integer $r\ge1$. In one dimension use the points $\sum_{j=1}^r \omega_j b_0^{j-1}$ for $\omega_j\in\{0,1\}$ and fixed $0<b_0<2^{-p-1}$. Take their $p$-fold product, rescale by a small positive factor and translate by the first $p$ coordinates of $\pi$. All nodes lie in a compact interior region of the simplex.

Two estimates explain this choice. A tour from $\pi$ through the nodes has bounded length. The edges from a digit prefix of length $j$ to its children have length $O(b_0^j)$ before rescaling and there are at most $2^{p(j+1)}$ such edges. Traverse that tree in depth-first order. By taking the scale small we can spend half the available time on the tour at speed sufficiently low that $u(t)$ stays uniformly interior. Divide the remaining time equally into plateaus at the $k^p$ nodes. Second, each univariate Lagrange cardinal has absolute coefficient sum at most $e^{C k}$. Among the other points, $k/2^{j+1}$ first differ at digit $j+1$ and have distance at least $c b_0^j$. The negative logarithm of the product of distances is at most $C k\sum_{j\ge0}(j+1)2^{-j}$. The numerator costs at most $C^k$. Thus each tensor cardinal has degree at most $p(k-1)$ and coefficient sum $e^{O_m(k)}$.

Independently at each plateau choose $\nu$ in \eqref{eq:couple} from $\lceil e^k\rceil$ equally spaced levels in a fixed feasible interval. Two choices differing anywhere give a difference of magnitude at least $e^{-C k}$ in the integral of $b(x,y)$ times the cardinal at that node. Consequently one ordinary monomial has such a moment gap, with a changed constant. Homogenize to the smallest even $D\ge p k$ using $(1,q)$. Lemma~\ref{le:word} applies to each monomial since $q(t)$ is uniformly Lipschitz. Thus for $n\ge e^{C' k}$ an entry of the difference of
\[
 n^{-1}\sum_{i=1}^n b(x_i,y_i)(1,q_i)^{\otimes D}
\]
still has magnitude at least $e^{-C''k}$. The early terms coincide. By Lemma~\ref{le:coeff} there is an $\ell_1$ unit-ball direction $\theta$ with a diagonal gap of this order.

Use constant and symbol-indicator input channels and a zero-initialized output channel. Uniform attention with $D_{\rm value}=I$ and a step $h=\min(1,T)$ supplies the positive-class logit
\[
 g h\tanh\left(v_0\ind_{\{x_i=1\}}+t\,\theta^\T(1,q_i)\right)
\]
for class one, with other logits zero. Here $v_0,t,g$ range over a fixed real cube inside $[-1,1]^3$. This uses separate local and average maps of norm at most one. The coefficient of $g v_0 t^D$ in \eqref{eq:loss} is
\[
 h(D+1)(-1)^{D/2}a_{D/2}\,
 n^{-1}\sum_i b(x_i,y_i)\big(\theta^\T(1,q_i)\big)^D .
\]
The difference of these coefficients is at least $e^{-O(k)}$ in magnitude. The response is bounded analytic on a common complex polydisk about zero. Apply Lemma~\ref{le:coeff} to obtain a real loss gap $e^{-O(k)}$. Taking $\partial_g$ at zero first gives the same argument in two variables for derivative queries.

There are at least $\exp(k^{p+1})$ words so distinguished. Take $k$ a power of two comparable to a small constant times $\min(\log n,L)$ when this is large. For bounded smaller horizons two different constant words are distinguished by a constant output channel and a class-one readout, also in its derivative. The packing bound proves \eqref{eq:one}.

\subsection{The exact horizon law on a binary alphabet}\label{sec:shortbinary}
The following separate argument strengthens the one-layer lower bound
to $c\min\{n,L^2\}$ on \emph{every} alphabet of size at least two.
In particular the one-layer cost for $m=2$ is
$\Theta(\min\{n,L^2\})$ at all horizons. The restriction to an
alphabet of size two is needed only for the matching upper bound.

Use the real-frequency short-interval inequality of
\href{https://people.tamu.edu/~terdelyi/papers-online/CA11.pdf}{Erd\'elyi,
Khodjasteh and Viola, Theorem~2.1} at unit spacing. If
$\lambda_0=0$, $\lambda_j\ge j$ and $|a_j|=1$, then for $0<u\le1$,
\[
 \max_{|t|\le u}\left|\sum_{j=0}^r a_j e^{\mathrm i\lambda_j t}\right|
 \ge e^{-C/u}.
\]
For completeness, the maximum version follows by writing the sum as
$f(z)$. We have $|f(2\mathrm i)|\ge1-\sum_{j\ge1}e^{-2j}>1/2$ and
$|f(x+\mathrm i y)|\le(1-e^{-y})^{-1}$ for $y>0$.
Intersect the disk centered at $2\mathrm i$ of radius $\sqrt{4+u^2}$
with the upper half-plane. Harmonic measure at the center of its circular
arc is dominated, on each subset, by the normalized angular measure on
the full circle, by the maximum principle. Thus the horizontal chord
has harmonic measure at least $\arctan(u/2)/\pi$. On the circular arc
the angular integral of $\log^+|f|$ is bounded uniformly. Measure
angle $\theta\in[-\pi,\pi]$ from the downward vertical and put
$\beta=\arctan(u/2)$. The height is
$\sqrt{4+u^2}(\cos\beta-\cos\theta)\ge c(|\theta|-\beta)^2$.
Apply the subharmonic mean inequality to $\log|f|$ at the center
to obtain the claim.

Take a large integer $K$ with $3K\le n$. Use $K$ copies of symbol two,
followed by $\lfloor K/2\rfloor$ triples. Triple $j$ is either $122$
or $212$, independently for $\lceil K/4\rceil\le j\le\lfloor K/2\rfloor$,
and fixed to $122$ earlier. Pad with symbol two, including the last
response. The only row in a triple with $b(x_i,y_i)\ne0$ is its
symbol one, always followed by two. Its weight is $1/m$ and its first
frequency coordinate is one of
\[
 r_j=\frac{j}{K+3j-2},\qquad s_j=\frac{j}{K+3j-1}.
\]
In the variable range $r_j-s_j\ge c/K$ and $s_{j+1}-r_j\ge c/K$.
Indeed the two numerators after cross multiplication are $j$ and
$K-j-2$. Thus the noncancelling atoms of the difference between any
two distinct words have separated frequencies and equal absolute weights.

Write $S_h$ for the difference of their empirical averages of
$b(x_i,y_i)q_{i,1}^h$, with the convention $q^0=1$. Multiply the
frequency coordinates of the noncancelling atoms by $C_0K$, for a
large absolute $C_0$, and subtract the least resulting frequency.
The ordered frequencies now satisfy the unit-spacing condition above.
Subtraction changes the exponential sum only by a phase. Taking
$u=1/\sqrt K$ gives a real $\xi$ with $|\xi|\le C_0\sqrt K$ and
\[
 \left|mn\sum_{h=0}^{\infty}\frac{(\mathrm i\xi)^h}{h!}S_h\right|
 \ge e^{-C\sqrt K}.
\]
Since $mn|S_h|\le 2K$, the tail beyond $C_1\sqrt K$ is at most
half the right hand side for a large fixed $C_1$, by the factorial
bound. The sum of absolute exponential-series coefficients is at most
$e^{C_0\sqrt K}$. Hence some $h\le C_1\sqrt K$ satisfies
$|S_h|\ge n^{-1} e^{-O_m(\sqrt K)}$.

Homogenize this monomial with a constant coordinate to the next even
degree and use the same polarization and gated loss coefficient as
above. Lemma~\ref{le:coeff} with $H=C_m(\sqrt K+\log(2n))$ gives a
loss separation of at least $e^{-C'_m(\sqrt K+\log(2n))}$, and likewise
for the derivative alone. If $\log(2n)\le c_0L$, take
$K=\lfloor c_1\min\{n,L^2\}\rfloor$ for sufficiently small fixed
$c_0,c_1$. The packing has $\exp(\Omega(K))$ words. Bounded smaller
horizons use the constant-word argument. When $\log(2n)>c_0L$, the
preceding Cantor construction already gives $\Omega(L^m)$ bits.

\subsection{Separating blocks on larger alphabets}\label{sec:rays}
For $m\ge3$ the first-layer lower bound at polynomial horizons can be much larger than the binary one. Prefix frequencies have a denominator given by the position. Ratios of affine functions of these frequencies remove that denominator.

\begin{proposition}\label{pr:rays}
For every fixed $m=p+1\ge3$, at sufficiently large $L$ and all horizons,
\[
 \cost_1(n,\eps;\infty)\ \ge\
 c_m\min\{n,(L/\log(2+L))^m\}.
\]
The constants may also depend on the fixed network budgets. As in Theorem~\ref{th:main} this holds for the loss alone or its derivatives alone with bounded width and uniform attention.
\end{proposition}
\begin{proof}
Let $k\ge2$, $B=k^2$, $S=k^{p-1}$ and $M=BS=k^{p+1}$. Use $S$ blocks of $B$ triples. Begin with a common prefix having $(p+2)M$ copies of symbol one and $M$ copies of each other symbol. End the prefix in symbol $m$. If $A$ counts ones and $P$ counts all symbols before a block, then
\[
 R=3A-P+2=(p+4)M+2
\]
at the beginning. We keep this invariant. Before block $b=0,\ldots,S-1$ require the counts for $2\le a\le p$ to be
\[
 C_a(b)=M+\lfloor b/k^{p-a}\rfloor .
\]
Within the block each triple is independently either $(1,m,m)$ or $(m,1,m)$. Both preserve $R$ and all $C_a$. Between successive blocks add the required increments in counts $C_a$. If these total $d$, also add $d$ ones and $d$ copies of $m$, ending on $m$. This restores $R$. Each count $C_a$ is nondecreasing and never exceeds $2M$. Thus the entire construction fits into $C_m' M$ positions. Pad by $m$ through position $n+1$.

Only the symbol-one row of a variable triple contributes to the difference in a moment weighted by $b(x_i,y_i)$ defined after \eqref{eq:couple}, always with weight $1/m$ before taking the difference. The preceding row ends in $m$ and all intervening words have choice-independent counts and transitions where that weight is nonzero. Write $z=3q_1-1$. On this symbol-one row the vector
\[
 (z,q_2,\ldots,q_p)=i^{-1}(R',C_2(b),\ldots,C_p(b))
\]
has $R'=R$ in the first alternative and $R'=R-1$ in the second. In particular all first alternatives of a given block lie on one ray.

Fix two words and a block where they differ. Write its digits as $d_2,\ldots,d_p$ in base $k$, most significant first with leading zeros. In the following product each index $t$ ranges from zero to $k-1$ unless excluded:
\begin{align*}
 F(q)={}&
 \prod_t\big((R-1)q_2-(M+t)z\big)
 \prod_{t\ne d_2}\big(Rq_2-(M+t)z\big)\\
 &{}\times\prod_{a=3}^p\prod_{t\ne d_a}
 \big(R(q_a-kq_{a-1})-((1-k)M+t)z\big).
\end{align*}
The first product kills every second alternative. It is nonzero on the target ray because $R$ cannot divide $M+d_2$. The other factors isolate the digits among first alternatives, by $C_a-kC_{a-1}=(1-k)M+d_a$ for $a\ge3$. Thus the only remaining differences are at first-alternative rows of the differing triples in our chosen block. The product is homogeneous in $(z,q_2,\ldots,q_p)$ of degree $D=O_m(k)$, with absolute coefficient sum in $q$ at most $\exp(O_m(k\log k))$. On its surviving ray it equals a common nonzero integer times $i^{-D}$. Its magnitude there is at least $\exp(-O_m(k\log k))$.

Let $i_0$ be the earliest surviving difference. The frequencies
\[
 \lambda_i=C_m'' M\big(q_{i_0,2}-q_{i,2}\big)
           =C_m'' M C_2(b)(1/i_0-1/i)
\]
start at zero, are separated by at least one for large fixed $C_m''$, and are $O_m(k^2)$ since all these positions are of order $M$ and span at most $3B$. The signed coefficients after division by $|F(q_{i_0})|$ have magnitudes $(i_0/i)^D$. The short-interval proof above uses only unit magnitude at zero and an upper bound of one elsewhere. With $u=1/k$ it gives some $|t|\le 1/k$ for which the signed exponential sum has magnitude at least $e^{-C k}$.

Truncate $e^{\mathrm i t\lambda_i}$ at degree $C_m''' k$ for a large enough fixed constant. Since $|t\lambda_i|=O_m(k)$, the factorial tail even after summing $B$ terms is below $e^{-C k}/2$. The truncated polynomial in $q_{i,2}$ has absolute coefficient sum at most $\exp(O_m(k\log k))$ by the binomial formula and $M=k^m$. Multiplying by $F$ and restoring the empirical weights gives some ordinary tagged moment of degree $O_m(k)$ with gap at least $n^{-1}\exp(-O_m(k\log k))$. The same homogenization, polarization and coefficient extraction as above give loss and derivative gaps at least $\exp[-O_m(k\log k+\log(2n))]$.

For $\log(2n)\le c_0L$ use $k$ the integer part of a small constant times $\min(n^{1/m},L/\log(2+L))$. Take $c_0$ and the latter constant sufficiently small. Each of the $M$ triples carries a bit. For bounded smaller $n$ use the constant words. For $\log(2n)>c_0L$ use the first packing of Section~\ref{sec:one}. This proves the proposition.
\end{proof}
Consequently at $n=\lceil L^\beta\rceil$ for fixed $\beta>0$ the log bit cost divided by $\log L$ tends to $\min(\beta,m)$. Up to $n=O((L/\log(2+L))^m)$ the order is linear in the horizon. The remaining multiplicative gap for other horizons is at most logarithmic to power $m$.

\subsection{Changing the activation}\label{sec:gates}

The storage and online \emph{upper} bounds for one and two layers, including the width bound, hold for any fixed real-analytic activation on $\R$. Examples include exact GELU, SiLU and softplus. A complex neighborhood of each required compact real interval suffices. To see this, put $H=M_0+1$, $R_0=H$ and, for activation $\phi$, take
\[
 R_{j+1}=R_j+T\max_{|v|\le H+(H+H^2)R_j}|\phi(v)|.
\]
Positivity of the attention weights bounds every state by $R_j$ in sup norm. With only two steps all real ranges, including the enlarged boxes used for interpolation, are compact and independent of width. The complex neighborhoods and bounds in Lemma~\ref{le:analytic} and Section~\ref{sec:Wup} can therefore be chosen uniformly, with constants depending on $\phi$. The local series and online feature arguments then apply unchanged. The converse using specific nonzero Taylor coefficients does not follow from analyticity alone.

\smallhead{A kink can cost polynomially many bits.}
For $\phi(v)=v_+=\max(0,v)$, one uniform layer of width three already requires
$\Omega(\min\{n,\eps^{-1/2}\})$ bits for historical linear means alone, or for next-symbol loss alone. The same lower bound holds for the readout derivative of the loss alone at the smooth parameter points used below. No convention at a kink is needed.

Use only symbols $1,m$. Fix $1\le K\le n/24$, set $r=\lfloor n/(24K)\rfloor$, and begin with $4Kr$ ones followed by $12Kr$ copies of $m$. In each of $K$ blocks independently choose
\[
 (1,m)^r m^r\quad\text{or}\quad m^r(1,m)^r,
 \qquad\text{then append the common string }1^{4r}m^r .
\]
Pad by $m$ through position $n+1$. Before block $j=0,\ldots,K-1$ the length and number of ones are $P=(16K+8j)r$ and $A=(4K+5j)r$. All choices give identical counts after the block. At the $t$th variable one, $1\le t\le r$, the two possible frequencies of symbol one are
\[
 q_t^+=\frac{A+t}{P+2t-1},\qquad
 q_t^-=\frac{A+t}{P+r+2t-1},\qquad
 q_t^+-q_t^-\ge \frac{1}{144K}.
\]
Both exceed $A/(P+r)$ since $2A<P$. Both are at most $(A+r)/P$, strictly below the next block's cutoff $(A+5r)/(P+9r)$ since $4P-9A-9r>0$.

For two different words use their \emph{last} differing block. Choose an irrational $\theta$ strictly between $A/(P+r)$ and the smallest of its listed variable frequencies. Initialize two static indicators for $x=1$ and $x=m$ and a zero output. With $h=\min(1,T)$, unit value map and zero scores, read
\[
 z_i=h\big(q_{i,1}-\theta-\ind_{\{x_i=m\}}\big)_+ .
\]
The local and average rows have norm one. Give the static rows bias $-1$ and zero weights. All preactivations on the words avoid zero. Earlier variable positions have zero output, and later blocks coincide. Fixed pieces contribute equally, since any boundary response that can change follows $m$. The $r$ selected ones all have response $m$. Their mean readout gap over the word is at least $hr/(144Kn)$. With first logit $z_i$ and other logits zero, their loss has derivative at least $1/m$ in $z_i\ge0$. The derivative of the mean loss in the first readout coefficient at coefficient zero gives exactly $1/m$ times the mean gap. Each separation is therefore $\Omega(K^{-2})$ since $r\ge n/(48K)$. Take $K$ the integer part of a small constant times $\min(n,\eps^{-1/2})$ and use the $2^K$ words. Bounded smaller horizons use constant words. Two identical steps of size $h/2$ give the same outputs because neither static coordinate changes. This lower bound does not determine the optimal ReLU rate.

\smallhead{Supervised prediction.}
The ReLU online cost also admits a polynomial lower bound with growing width. Use $\lfloor n/2\rfloor$ copies of $m$ followed by ones, so the first frequency crosses $[1/8,3/8]$ in steps of order $1/n$. Split this interval into $K$ equal pieces of length $w=1/(4K)$. For each left endpoint $a$ use three uniform hinge channels to form
\[
 T_a(q)=(q-a)_+-2(q-a-w/2)_++(q-a-w)_+ .
\]
The first logit $h\sum_a \sigma_a T_a(q_{i,1})/(4K)$ with independent fair signs $\sigma_a$ and zero other logits respects the row bounds. On the middle half of each piece its class-one probability differs from $1/m$ by at least $c/K^2$ in the chosen direction. Generate labels independently conditional on the signs. Each piece has at least $cn/K$ middle rows, so thresholding its class-one frequency at $1/m$ gives error at most $\exp(-c'n/K^5)$. Taking $K$ a sufficiently small multiple of $n^{1/5}$ gives $\Omega(n^{1/5})$ regret by the information argument in Section~\ref{sec:online}. This uses separate labels.

\section{Programming the second average}\label{sec:lower}
\smallhead{Proof plan.}Build small features that single out grid nodes. Vary the time at each node so an integral stores a prescribed vector. Use the next response on a flat part of the path to mark a choice and a polynomial to recover it.

We now prove \eqref{eq:lw}. Fix $s,\ell\ge1$ and put
\[
 M=(\ell+1)^s,\qquad
 k=\min\{j\ge1:(j+1)^p-1\ge s+3\},\qquad R=(k+1)^p-1 .
\]
Then $k=\Theta_m(s^{1/p})$ and $R=O_m(s)$. We use $M$ blocks of equal duration $\Delta=(1-t_0)/M$. In the first $p$ coordinates write
\[
 q(t)=\pi+\omega v(t),\qquad \omega=M^{-A},\qquad v(t)\in[0,1]^p,
\]
where $A$ is a sufficiently large constant depending only on the fixed class. The last coordinate is determined by the sum constraint. The small radius allows enough motion in every block. A first-layer network must pay for resolving this radius.

\subsection{A bank of small nonlinear features}
Let $\mathcal V$ be the tensor grid of the $k+1$ Chebyshev--Lobatto nodes $(1-\cos(j\pi/k))/2$ in each coordinate. It contains zero. A cardinal at a node equals one there and zero at every other node.

\begin{lemma}[Scaled cardinals]\label{le:feat}
There are $O_m(s)$ functions
\[
 f_j(v)=\tanh(b_*+\omega w_j^\T v),\quad
 \nm{w_j}_1\le1/2,\qquad |b_*|\le1/4,
\]
and functions $F_r$, one per node of $\mathcal V$, with the following properties.
\begin{enumerate}
\item $F_r$ are exact cardinals, bounded by $C_m$ on the cube and with $C^1$ norm at most $e^{C_m k}$ on $[-1,2]^p$.
\item For a common $0<\lambda\le1$ satisfying $\log(1/\lambda)\le C_m k(1+\log(1/\omega))$, each $\lambda F_r$ is a linear combination of the $f_j$ with absolute coefficient sum at most one. We define $F_r$ everywhere by this representation.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $K=p k$. For $b_*=\exp(-C K)$ with $C$ large, every Taylor coefficient $c_d$ of $\tanh(b_*+z)$ for $0\le d\le K$ has magnitude at least $e^{-C'K}$. For odd $d$ use the zero-bias lower bound above. For even $d$ the linear term in $b_*$ is $(d+1)$ times the nonzero coefficient of degree $d+1$ at zero. Cauchy estimates on fixed disks bound the remainders after the constant and linear terms by $e^{O(K)} b_*^2$. In particular $c_0=\tanh(b_*)=b_*+O(b_*^3)\ge b_*/2$.

Use an equally spaced tensor grid for $w$ on $[-1/(2p),1/(2p)]^p$ with $K+1$ nodes per axis. Interpolation recovers any power coefficient of a polynomial of degree at most $K$ in each variable by a linear combination of these values of absolute sum at most $e^{C_m K}$, by the Lagrange estimate in Lemma~\ref{le:coeff} and rescaling. Apply this to the Taylor polynomial
\[
 \sum_{d=0}^K c_d \omega^d (w^\T v)^d.
\]
The coefficient for $w^\alpha$, $|\alpha|\le K$, equals $c_{|\alpha|}\omega^{|\alpha|}\binom{|\alpha|}{\alpha}v^\alpha$. Use the actual activations in place of the truncation and divide by the indicated scalar. The resulting approximation of $v^\alpha$ has coefficient norm bounded by $e^{O_m(K)}\omega^{-K}$ and $C^1$ error at most $e^{O_m(K)}\omega$ on $[-1,2]^p$. Indeed the undivided Taylor remainder and its first derivatives there cost at most $e^{O(K)}\omega^{K+1}$.

Univariate polynomial cardinals on the chosen cosine grid have an expansion in the shifted basis $T_j(1-2v)$ with each coefficient bounded by $2/k$. To see this, the cosine columns $\cos(ij\pi/k)$, $0\le j\le k$, are orthogonal for endpoint weights $1/2$ and other weights one. Their squared norms are $k/2$ or $k$, by summing cosines of sums and differences. The indicator vector of any single node has the claimed coefficients. Consequently each tensor cardinal is bounded by $4^p$ on the cube. Its power coefficient sum is at most $e^{O_m(k)}$ by the Chebyshev recurrence. Approximate it using the monomials just constructed. The error in $C^1$ on the enlarged cube is at most $e^{O_m(k)}\omega$.

As $\log M\ge s\log 2$ we can take $A$ large enough that the last error is at most $1/(10(R+1))$. The matrix with rows the approximate functions and columns their nodal values differs from the identity by at most $1/10$ in maximum absolute row sum. Left multiplication by its inverse gives exact cardinals with at most a constant factor in the bounds. Choose a common inverse coefficient bound for $\lambda$, decreasing it to at most one if necessary. The number of activations is $(K+1)^p=O_m(s)$.
\end{proof}

\subsection{Deleting the initial average and the drift of a block}
Discard the zero-node cardinal. Write $F=(F_1,\ldots,F_R)$ for the others. In each block the unmodified path visits the $R$ nonzero nodes one by one, each time moving linearly from zero and returning to zero. Total transit time over all $2R$ legs is $\Delta/(16R)$, split equally. The dwell at each nonzero node is
\[
 \tau_d=\Delta/(4R).
\]
Spend the remaining time at zero at the end. Since the speed of $v$ is at most $32R^2/\Delta$ in sup norm, taking $A$ large keeps \eqref{eq:flow} uniformly interior through every motion.

Consider the two vectors in $\R^R$
\[
 \int_{\text{one unmodified block}} F(v(t))\,\ud t,\qquad
 \sum_{i=1}^{n_0} F\big((q_i-\pi)/\omega\big).
\]
The latter uses actual discrete frequencies on the common prefix. Some scaled arguments can be very large. We delete this vector exactly, with no bound on its magnitude.

\begin{lemma}[Two constraints]\label{le:pivot}
There are $s+1$ linear combinations $G_r$ of the retained cardinals, each of absolute coefficient sum at most three, annihilating both vectors. There are $s+1$ distinct free nodes on which the values of the $G_r$ form the identity. Every $G_r$ is zero at zero and is supported on at most three nodes when restricted to the grid.
\end{lemma}
\begin{proof}
Take a maximal independent subset of the two rows, of size $b\le2$. If $b>0$, choose $b$ columns maximizing the absolute determinant of the resulting square submatrix. Each remaining column is a combination of those columns with coefficients of magnitude at most one by Cramer's rule. Subtract that combination of pivot cardinals from the cardinal of the given column. The resulting row annihilates both constraints. For $b=0$ keep the cardinals unchanged. There are at least $R-2\ge s+1$ free columns.
\end{proof}

Enumerate the following $M$ vectors in any fixed order, placing a constant coordinate first,
\[
 \zeta_j\in\{1\}\times\{0,1/\ell,\ldots,1\}^s,\qquad j=1,\ldots,M,
 \qquad \zeta_0=0 .
\]
Change the dwell at free node $r$ in block $j$ by
\[
 (\tau_d/2)(\zeta_{j,r}-\zeta_{j-1,r}).
\]
Use the opposite total change at zero. Every nonzero dwell remains between $\tau_d/2$ and $3\tau_d/2$. The last $\Delta/4$ of the block still lies at zero. Call this its marker. Transits are unchanged up to translation in time. The two constraints and the cardinal values imply exactly
\begin{equation}\label{eq:address}
 \int_{t_0}^t G(v(z))\,\ud z=(\tau_d/2)\zeta_j\qquad\text{on marker }j .
\end{equation}
All partial accumulated integrals have sup norm $O_m(\tau_d)$, since at most three nonzero dwells contribute to any coordinate in a block, total transit time is $\tau_d/4$, and the value at the preceding marker is bounded by $\tau_d/2$. This last bound avoids raising a factor growing with $s$ to a large power.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.88cm,font=\small]
\fill[pine!11] (8.4,0) rectangle (11.2,2.1);
\draw[navy,->] (0,0)--(11.7,0) node[right] {$t$};
\draw[navy,->] (0,0)--(0,2.55) node[above] {$v$};
\draw[navy,thick] (0,0)--(.5,1)--(1.55,1)--(2.05,0)--(2.55,1.75)--(4.2,1.75)--(4.7,0);
\draw[navy,densely dotted,thick] (4.7,0)--(5.85,0);
\draw[navy,thick] (5.85,0)--(6.35,.8)--(7.1,.8)--(7.6,0)--(11.2,0);
\draw[clay,line width=1.7pt] (3.6,1.75)--(4.2,1.75);
\draw[clay,dashed] (3.6,1.75)--(4.1,0);
\node[navy] at (1.05,1.4) {$1$};
\node[navy] at (6.7,1.2) {$R$};
\node[clay] at (3.9,2.35) {$\frac{\tau_d}{2}(\zeta_{j,r}-\zeta_{j-1,r})$};
\node[pine,align=center] at (9.8,1.06) {marker\\$V(t)=\zeta_j/t$\\$\nu_j=\pm\nu_*$};
\draw[navy,<->] (0,-.4)--(11.2,-.4);
\node[navy,fill=white] at (5.6,-.4) {one block of length $\Delta$};
\end{tikzpicture}
\caption{A scalar projection of a visit to the nonzero grid nodes. An extended dwell (red) takes time from the rest at zero. The marker occupies the last quarter, where the transition law changes without moving the histogram. Transit lengths are exaggerated.}
\end{figure}

\smallhead{The binary choices.}
Use \eqref{eq:couple} with $\nu=\pm\nu_*$ independently on each marker for a fixed small $\nu_*>0$. Elsewhere use $J=uu^\T$. These $2^M$ histories have the same continuous $q$ and the same programmed integrals. Turn each into a word by Lemma~\ref{le:word}, keeping the prescribed prefix and the following input fixed.

\subsection{Separation before applying the gate}
For $i>n_0$ define the discrete vector and its continuous counterpart
\[
 V_i=\frac{2}{\tau_d i}\sum_{u\le i}G\big((q_u-\pi)/\omega\big),\qquad
 V(t)=\frac{2}{\tau_d t}\int_{t_0}^t G(v(z))\,\ud z.
\]
The prefix contribution to $V_i$ is exactly zero. We have $\sup_t\nm{V(t)}_\infty\le C_m$ and $\operatorname{Lip} V\le C_m/\tau_d$. On markers $V(t)=\zeta_j/t$. Uniformly for sufficiently large $n$ with $\log n\ge C s\ell$,
\begin{equation}\label{eq:discrete}
 \max_{i>n_0}\nm{V_i-V(i/n)}_\infty
 \le \frac{e^{C_m k}}{\omega \tau_d}\,C_m n^{-1/2}
 \le e^{O_m(s\log(\ell+1))}n^{-1/2}.
\end{equation}
Indeed the word approximation keeps the scaled points in $[-1,2]^p$ since $C_m n^{-1/2}/\omega\le1$. The first derivative bound controls this perturbation. For the remaining Riemann sum, $v(t)$ has speed $O_m(1/\omega)$, giving the same estimate with $1/n$ in place of $1/\sqrt n$.

Take the smallest even $D\ge s\ell$. Compare the tensors
\begin{align*}
 \mathcal A_{\rm word}&=n^{-1}\sum_{i>n_0} b(x_i,y_i)V_i^{\otimes D},\\
 \mathcal A_{\rm path}&=\int_{t_0}^1 \left(\sum_{x,y}b(x,y)J_{xy}(t)\right)V(t)^{\otimes D}\,\ud t.
\end{align*}
Their coordinatewise difference is at most $e^{O_m(s\ell)}n^{-1/2}$. For each entry apply \eqref{eq:discrete} to a product of $D$ bounded coordinates using telescoping. Then apply Lemma~\ref{le:word} with test the corresponding continuous product, of Lipschitz constant at most $D C_m^D/\tau_d$. These bounds are on the normalized moments. Estimating the final loss directly at this accuracy would lose the small signal.

For two distinct marker assignments, the difference of their path tensors is
\[
 -\sum_{j=1}^M(\nu_j-\widetilde\nu_j)
 \left(\int_{\text{marker }j}t^{-D}\,\ud t\right)\zeta_j^{\otimes D}.
\]
Select a differing index. Its tensor product cardinal on the last $s$ grid coordinates has degree at most $s\ell$ and absolute coefficient sum $e^{O(s\ell)}$ by equally spaced interpolation. Multiply each monomial by the appropriate power of the first coordinate to reach degree $D$. Evaluation on the difference, using one tensor entry per monomial, now has magnitude at least $2\nu_*\Delta/4$. Hence some entry differs by at least $e^{-O(s\ell)}$. The factor $t^{-D}$ is common to every monomial on a given marker precisely because of homogenization. For $\log n\ge C s\ell$ with $C$ large, the discrete tensors retain this separation. Lemma~\ref{le:coeff} gives a real $\theta$ with $\nm{\theta}_1\le1$ and diagonal gap at least $e^{-O(s\ell)}$.

\subsection{Realization with a single repeated update}
Use static symbol indicators, a bank of initially zero channels for Lemma~\ref{le:feat}, and one initially zero output coordinate. Use $Q=0$, value map identity and $h=\min(1,T)/2$ at both applications. The bank reads the average of the first $p$ indicator coordinates with rows $w_j$ and bias $b_*-w_j^\T\pi$. Its first output is $h f_j((q_i-\pi)/\omega)$. Each bias and each map satisfies the unit bound. The static indicators never change.

The output coordinate reads $v_0\ind_{\{x_i=1\}}$ locally. From the prefix average of the bank it takes $t/3$ times the linear combination representing $\lambda\theta^\T G$. The row sum is bounded by $|t|$ by the two lemmas. At the first step this average is zero. The second step reads the bank from the first. Thus after two identical applications its value at a later row is exactly
\begin{equation}\label{eq:read}
 h\tanh(v_0\ind_{\{x_i=1\}})+
 h\tanh\left(v_0\ind_{\{x_i=1\}}+t\,h\lambda \tau_d\,\theta^\T V_i/6\right).
\end{equation}
The output channel feeds no other channel. Multiply it by $g$ for class one, with zero other logits. Early loss terms agree, including the last prefix response.

As in the one-layer proof, the difference of coefficients of $g v_0 t^D$ in the two losses is the diagonal tensor difference times
\[
 h(D+1)(-1)^{D/2}a_{D/2}\,(h\lambda \tau_d/6)^D .
\]
Its magnitude is at least
\[
 \exp\big(-C D(1+\log(1/\tau_d)+\log(1/\lambda))-Cs\ell\big)
 \ \ge\ \exp\big(-C' k s^2\ell\log(\ell+1)\big).
\]
Here $D\le2s\ell$, $\log(1/\tau_d)=O_m(s\log(1+\ell))$ and $\log(1/\lambda)=O_m(k s\log(1+\ell))$. Discretization controlled the normalized moments before multiplication by $(h\lambda \tau_d/6)^D$. This is why the horizon only needs $\log n\ge Cs\ell$.

The scalar losses are bounded analytic on a common complex polydisk in $(g,v_0,t)$ by the actual unit-row network. In particular the bound does not require normalized features to stay small during the initial discrete prefix. Lemma~\ref{le:coeff} supplies a real gap with the same order in the exponent. Taking the derivative in $g$ at zero works separately as before. The $2^M$ words therefore require at least $M-O(1)$ bits at the stated precision, which proves \eqref{eq:lw}.

Finally choose $\ell=1$ and $s$ a sufficiently small constant times $\min(\log n,L^a)$ rounded down when this quantity is large. The bounded remaining cases follow from the two constant words, using an unchanged lookup coordinate and two identical zero updates. This proves \eqref{eq:two} and completes the storage theorems.

\subsection{A matching lower bound at three layers}\label{sec:threelower}

The multiset count in Section~\ref{sec:threeupper} suggests a sparse choice of addresses. With $r$ factors we can distinguish $\binom{r^2}{r}$ subsets by taking one monomial per subset. Only $O(\log r)$ inner coordinates are needed to select one of the $r^2$ entries to change. The extra layer integrates these changes.

\begin{theorem}[Three layers]\label{th:three}
For sufficiently large $L$, uniformly in $n$,
\[
 \log(1+\cost_3(n,\eps;\infty))
 =\Theta\left(\min\left\{\log(2n),\frac{\sqrt L}{(\log L)^{1/(2p)}}\right\}\right).
\]
The lower bound holds for the loss alone or its directional derivatives alone, with three identical uniform updates.
\end{theorem}
\begin{proof}
Let $r$ be a large even integer. Put $M=\binom{r^2}{r}$, $S=\log M=\Theta(r\log r)$ and $\Delta=(1-t_0)/M$. We will use $\log n\ge C S$. Use $M$ consecutive blocks of length $\Delta$ on $[t_0,1]$, enumerating all $r$-subsets $E_j$ of $[r^2]$ in any order. Write $z_j=\ind_{E_j}$ and $z_0=0$. Here $r^r\le M\le(er)^r$. The last half of each block is a marker.

\smallhead{Inner controls.}
Let $b=\lceil\log_2(r^2+1)\rceil$ and let $D$ be the smallest odd integer at least $b$. Choose two large fixed constants $A_1>12$, then $A_2>A_1+2$. Use length $\tau_1=e^{-A_1 S}$ for a single transition, and radius $\omega=e^{-A_2 S}$ for the motion $q=\pi+\omega v$. Apply Lemmas~\ref{le:feat} and~\ref{le:pivot} with $b$ in place of $s$, using an unmodified transition of length $\tau_1$ in place of the unmodified block. The proof of Lemma~\ref{le:feat} applies at this smaller radius since $S\gg b$. Thus $k=O_m(b^{1/p})$, $R=O_m(b)$, and the $b+1$ functions $G$ annihilate the initial discrete sum and the integral over a transition. They vanish at zero. As before $\lambda G$ has coefficient sum at most three per coordinate in the bank, with $\log(1/\lambda)=O_m(k S)$.

Put $d_1=\tau_1/(4R)$ and define
\[
 W(t)=\frac{2}{d_1 t}\int_{t_0}^t G(v(a))\,\ud a,\qquad
 W_i=\frac{2}{d_1 i}\sum_{u\le i} G((q_u-\pi)/\omega).
\]
For any $w\in\{-1,1\}^{b+1}$ the dwell changes $d_1 w/2$ at the free nodes increase $tW(t)$ by $w$. Use the opposite changes to decrease it by $w$. These dwell changes are offset by the opposite total change at zero. Each transition begins and ends at $v=0$. Its speed in $q$ is $O_m(\omega R^2/\tau_1)$, so the flow is feasible. We will always go from zero to $w$, hold at $v=0$, and return to zero before the next such operation. The three-node support and transit bound of Section~\ref{sec:lower} give $\sup_t\nm{W(t)}_\infty\le C_m$ also during transitions. We have $\operatorname{Lip}W\le C_m/d_1$.

\smallhead{Selecting an entry.}
Use $r^2+1$ distinct codes $\alpha\in\{-1,1\}^b$. On coordinates $w_0,\ldots,w_b$ put
\[
 P_\alpha(w)=w_0^{D-b}\prod_{j=1}^b \frac{w_0+\alpha_j w_j}{2}
\]
which is a product of $D$ linear forms of $\ell_1$ norm one. At $w=\sigma(1,\beta)$ its value is $\sigma\ind_{\{\beta=\alpha\}}$ for $\sigma=\pm1$. Delete one pivot code $\alpha_*$ maximizing $|\sum_{i\le n_0}P_\alpha(W_i)|$. Subtract a multiple of $P_{\alpha_*}$ of magnitude at most one from each remaining polynomial to annihilate its initial sum. If the maximum is zero use zero multiples. These choices use only the common prefix. Denote the resulting vector by $P$, indexing the remaining codes by $[r^2]$. On these codes $P$ still selects exactly the signed coordinate requested. The deletion targets the degree-$D$ coefficient alone. This second deletion is needed because normalized values on the common prefix can be very large.

\smallhead{Writing a subset.}
Put $d_2=\Delta/(16r)$ and
\[
 U(t)=\frac{1}{d_2 t}\int_{t_0}^t P(W(a))\,\ud a,\qquad
 U_i=\frac{1}{d_2 i}\sum_{u\le i}P(W_u).
\]
Split the first half of block $j$ into $2r$ slots of length $\Delta/(4r)$. For each nonzero entry of $z_j-z_{j-1}$ use one slot, leaving unused time at $v=0$ with $tW(t)=0$. Take the transition to the signed code $w=\sigma(1,\alpha)$ for that entry. Hold it until $\int_{\rm hold}t^{-D}\,\ud t=d_2$ and return. This fits since the hold lasts at most $d_2$ and $2\tau_1\ll d_2$. Its integral of $P(W)$ is exactly $d_2$ times the signed coordinate vector. Summed over \emph{all} transitions, the unwanted contribution to $tU(t)$ is bounded by
\[
 4Mr\,\tau_1\,2C_m^D/d_2\le e^{-10S}
\]
for large fixed $A_1$, since $D=O(\log r)$. Ignoring transitions, each cumulative coordinate before division by $t$ stays in $[0,1]$, by changing each differing entry once. Hence $U$ is uniformly bounded, $\operatorname{Lip} U\le e^{O_m(S)}$, and on marker $j$,
\[
 \nm{U(t)-z_j/t}_\infty\le 3e^{-10S}.
\]

\smallhead{Separation on words.}
Choose $\nu=\pm\nu_*$ independently on every marker in \eqref{eq:couple}, with the unperturbed flow elsewhere. All markers have $q=\pi$. Apply Lemma~\ref{le:word} with the same prefix and following symbol. For $i>n_0$, the argument of \eqref{eq:discrete} gives
\[
 \nm{W_i-W(i/n)}_\infty\le e^{O_m(S)}n^{-1/2}.
\]
Indeed the amplification is at most $C_m e^{C_m k}/(\omega d_1)$, and $n$ can be taken large enough that the scaled points remain in $[-1,2]^p$. On the bounded post-prefix range $P$ is Lipschitz with constant at most $2D C_m^{D-1}$ in sup norm, enlarging $C_m$ if necessary. Its discrete prefix sum vanishes exactly. Replacing $W_i$ by $W(i/n)$, then using the Riemann sum error for $P(W)$ and dividing by $d_2(i/n)$, gives the same $e^{O_m(S)}n^{-1/2}$ bound for $U_i-U(i/n)$. All normalized errors here precede the small amplitude of the network.

Compare the tagged tensors $n^{-1}\sum_{i>n_0} b(x_i,y_i)U_i^{\otimes r}$ for two assignments. Telescoping products and applying Lemma~\ref{le:word} as in Section~\ref{sec:lower} costs $e^{O_m(S)}n^{-1/2}$ per entry. In the difference of the continuous tensors only markers remain. Replacing $U(t)$ by $z_j/t$ there costs $O(r C_m^r e^{-10S})=o(\Delta)$. Choose any differing marker $j$. The monomial $\prod_{a\in E_j}U_a$ vanishes on every other ideal marker since all subsets have size $r$. The corresponding ideal difference has magnitude $2\nu_*\int_{\text{marker }j} t^{-r}\,\ud t\ge \nu_*\Delta$. Thus for $\log n\ge C S$ with large $C$, polarization gives an $\ell_1$ unit-ball vector $\theta$ with diagonal gap at least $e^{-O_m(S)}$.

\smallhead{Reading the two integrals with tied parameters.}
Use the same static inputs and first bank as before with $h=\min(1,T)/3$. Add a middle bank, initially zero. For each code write $P_\alpha=\prod_{j=1}^D L_j$ with the linear forms above. For each sign vector $\sigma\in\{-1,1\}^D$ use one channel reading the first bank average with the row representing
\[
 (u\lambda/3)\psi_\sigma^\T G,\qquad
 \psi_\sigma^\T=D^{-1}\sum_{j=1}^D \sigma_j L_j .
\]
Here $u$ is a scalar parameter in $[-1,1]$. The row norm is at most one. The middle bank is zero after step one. At step two this channel equals
\[
 h\tanh\big(u h\lambda d_1\psi_\sigma^\T W_i/6\big).
\]
Take the signed average of these channels with weights $2^{-D}\prod_j\sigma_j$ per code. All coefficients below degree $D$ in $u$ vanish, since every sign must occur. The degree-$D$ coefficient is $\kappa P_\alpha(W_i)$ with
\[
 \kappa=h(-1)^{(D-1)/2}a_{(D-1)/2}\frac{D!}{D^D}
              (h\lambda d_1/6)^D .
\]
Perform the pivot subtraction on these averages, giving a vector $B_i(u)$ with leading coefficient $\kappa P(W_i)$ and row norms at most two.

The output channel uses $v_0\ind_{\{x_i=1\}}$ locally and $(z/2)\theta^\T$ on the prefix average of these combinations of the middle bank. All operations defining the combinations are one linear row folded into the output's average map. Take $|z|,|v_0|\le1$. The first two updates see zero middle bank. Later changes to the first bank cannot enter the output by step three, since the updates are simultaneous. In the third preactivation the coefficient of $zu^D$ is $\kappa d_2\theta^\T U_i/2$, with no lower power of $u$ in the $z$ term. All maps are identical across the three applications, with $Q=0$ and identity value map. The middle bank has $(r^2+1)2^D=O(r^4)$ channels.

Read the output with class-one multiplier $g$. In the difference of losses the coefficient of $g v_0 z^r u^{Dr}$ is precisely the diagonal gap above times
\[
 h(r+1)(-1)^{r/2}a_{r/2}(\kappa d_2/2)^r .
\]
Only the leading middle coefficients enter because the $z$ degree forces $r$ factors. Earlier rows agree. Since $D!/D^D\ge e^{-D}$ and $\log(1/d_1)+\log(1/d_2)=O(S)$, we have $\log(1/|\kappa|)=O_m(DkS)$. The logarithmic cost of the loss coefficient is $O_m(S+rDkS)=O_m(S^2(\log S)^{1/p})$, using $rD=O(S)$. The actual networks have uniformly bounded analytic responses on a common complex polydisk in these four parameters by their row bounds. Lemma~\ref{le:coeff} therefore gives a real gap of at least $\exp(-C S^2(\log S)^{1/p})$. Differentiating in $g$ at zero gives the derivative-only version.

For $L\ge C S^2(\log S)^{1/p}$ the $2^M$ assignments require $M-O(1)$ bits. Consecutive large even choices of $r$ give comparable $S$. Take $S$ comparable to a sufficiently small multiple of the minimum in the theorem. Bounded cases use constant words. Proposition~\ref{pr:threeupper} gives the opposite inequality.
\end{proof}

\section{What it costs to learn online}\label{sec:online}
\smallhead{Proof plan.}Expose local products as features available before the response. For the lower bound put every group on one common input sequence. A separation argument then yields many simultaneous choices of group means.

The information problem has a counterpart in sequential prediction. The same rates arise with a different quantifier order. A common record answers questions chosen after a history. Here a learner must make each prediction before its outcome arrives and compete with the best fixed reader in hindsight.

On round $i$ the learner sees $x_i\in[m]$, predicts a law $P_i$ over $[m]$ and receives $y_i\in[m]$. Inputs and labels can now be distinct streams. Comparator $f$ uses \eqref{eq:head}--\eqref{eq:update} on $x_{1:i}$ only and a softmax readout. Define cumulative regret in nats by
\[
 \mathcal R_J(n)=\inf_P\sup_{x,y}
 \left\{\sum_{i\le n}-\log P_i(y_i)-\inf_{f}\sum_{i\le n}-\log f(y_i\mid x_{1:i})\right\}.
\]
The learner may use past labels. The comparator may have any finite width and up to $J$ layers. A deterministic learner suffices by convexity. The bounds below also apply to expected regret of randomized learners.

\begin{theorem}[Online prediction]\label{th:regret}
As $n\to\infty$, for fixed $m,T,M_0$,
\[
 \mathcal R_1(n)=\Theta((\log n)^m),\qquad
 \log(1+\mathcal R_2(n))=\Theta((\log n)^{(m-1)/(2m-1)}).
\]
The two-layer lower bound permits just the same uniform update twice. Both lower bounds hold with a fixed input sequence even if it is disclosed ahead of time. Both upper bounds also hold on actual shifted labels. The matching lower bounds here use separate labels.
\end{theorem}

\subsection{Learning unknown local coefficients}
On each round construct a vector of real features of the available input prefix, each bounded by one. For one layer use $((q_i-q_*)/\rho)^\beta$ through degree $C\log n$, with indicators for the current symbol and cell. Every comparator logit is a linear combination with coefficient $\ell_1$ norm bounded by a fixed constant, to error $1/n$, using Lemma~\ref{le:analytic}. The feature dimension is $O((\log n)^p)$.

For two layers use the blocks in Section~\ref{sec:upper} with $L=\log n$, with \emph{no} erased prefix. Predict uniformly for the first $\min(n,\lceil1/\delta\rceil)$ rows at regret at most $\lceil1/\delta\rceil\log m$. On the remaining rows the preceding length $P$ is positive. There are $O(\delta^{-1}\log(2n))$ blocks. Use exact centers. At row $i$ use the current products $A(i)/r^{\rm cost}$ through cost $K$, tagged by current input alone. Treat every block as a separate online learning problem. At the beginning of the block, a comparator has some unknown vector of coefficients for each logit, determined by its parameters and earlier history. The proof of Lemma~\ref{le:local} gives a fixed bound on each coefficient $\ell_1$ norm and $1/n$ error on the whole block. No later source or response is needed to form the features. Variables \eqref{eq:Y} can be updated by addition. The number of features per block and the number of blocks are both at most $\exp(O((\log n)^a))$.

One proof of the upper bounds is to grid the coefficient vectors in each block to $\ell_1$ error $1/n$ and use the uniform mixture of these predictors updated by likelihoods. In dimension $D$ the log number of experts per block is $O_m(D\log(2n))$ by the volume bound for a ball of constant radius in its own norm. The negative log likelihood of the mixture is at most this amount above that of any expert. Log loss changes by at most twice the sup norm error in logits, so total approximation loss is $O(1)$. Summing proves the two upper rates. The next paragraph gives a smaller implementation.

\smallhead{Implementation by online Newton steps.}
Use the standard online Newton method \cite{ons,ag} in the product of the $m$ coefficient balls, starting at zero in each block. Let $w$ concatenate the coefficients. For the log loss $\ell_i$ with gradient $g_i$ at $w_i$, throughout the domain
\[
 \ell_i(w)\ge\ell_i(w_i)+g_i^\T(w-w_i)+\tfrac{\kappa}{2}(g_i^\T(w-w_i))^2
\]
for fixed $\kappa>0$. Indeed set $s$ equal to the vector of logit changes. The first derivative at zero along the segment is $\sum_j p_j s_j-s_{y_i}$ under the initial softmax $p$. The second derivative anywhere is the variance of $s$ under a softmax with each probability at least $\lambda$, by bounded logits. This variance is at least $\lambda$ times the variance under $p$, which in turn is at least $p_{y_i}$ times the squared first derivative. Thus $\kappa=\lambda^2$ suffices.

Set $A_0=I$, $A_i=A_{i-1}+\kappa g_i g_i^\T$ in local block indices. Project $w_i-A_i^{-1}g_i$ onto the domain in the $A_i$ metric to get $w_{i+1}$. Expanding the squared distance to any comparator $w$ and using nonexpansiveness gives
\[
 2(\ell_i(w_i)-\ell_i(w))
 \le \nm{w_i-w}_{A_{i-1}}^2-\nm{w_{i+1}-w}_{A_i}^2
     +g_i^\T A_i^{-1}g_i.
\]
Here $\nm v_A^2=v^\T A v$. The last terms sum to at most $\kappa^{-1}\log\det A_{\rm end}$ by the determinant lemma and $x/(1+x)\le\log(1+x)$. Since $\nm{g_i}_2^2=O_m(D)$, the trace bound gives $O_m(D\log(2n))$ regret per block. This requires a matrix of order $mD$ and a convex quadratic projection per round, with no enumeration of networks. The claim is in exact computation. Numerical conditioning and constants can be prohibitive.

\subsection{From separating tests to simultaneous predictions}
For the converse we need more than many pairwise distinct questions. We first give an elementary geometric argument that supplies a large family of predictors on a \emph{common} design.

Fix a deterministic input sequence and $M'$ disjoint nonempty groups of rows. Consider attainable class-one logits $z_i$ with all other logits zero, using only the uniform networks from a fixed construction with common step sizes. Allow arbitrary finite width. Their vectors of group averages form a symmetric convex set. Change the sign of the readout for symmetry. To mix networks, concatenate the lookups, use block diagonal maps, zero scores, and concatenate the readouts multiplied by the mixing weights. The norms are preserved and tied layers remain tied. If for every $c\in\R^{M'}$ with $\nm c_1=1$ some vector of group means has absolute inner product with $c$ at least $r_0$, the closure contains $[-r_0,r_0]^{M'}$ by separation. We can therefore realize every target in the cube up to arbitrary accuracy, with all individual logits bounded by a common constant.

Shrink all logits by $\eta_0=c_0 r_0$ for sufficiently small fixed $c_0$, taking $0<r_0\le1$. Uniformly in the original logits,
\[
 \Pr(y_i=1)=1/m+\eta_0(m-1)z_i/m^2+O(\eta_0^2).
\]
In each group choose a target from $B$ equally spaced levels in $[-r_0,r_0]$, with $B\ge2$. More generally use $\eta_0=c_0 r_0/B$ so the quadratic error is at most one eighth the minimum linear spacing. Approximate the group targets to $r_0/(10B)$ before shrinking. Choose the levels independently and uniformly. Generate all labels independently conditional on the choice, from the resulting reader. A group with $N$ rows can recover its level from the fraction of class-one outcomes with probability of error at most $2\exp(-cN r_0^4/B^4)$ by Hoeffding's inequality. Different probabilities within the group cause no problem.

If this error is below $1/10$ for each group, the information in all labels about the choices is at least $c M'\log B$. Indeed the conditional entropy of each choice is bounded by the binary error entropy plus $(1/10)\log(B-1)$, by revealing correctness and, on error, the alternative index. Sum the conditional entropies. Expected loss above the generating reader is at least this mutual information, since any online joint probability assignment incurs expected loss at least the entropy of the label vector and the generating law attains its conditional entropy. The best comparator in hindsight is at least as good as the generating reader. Thus it suffices to prove the uniform support bound $r_0$.

\smallhead{One layer.}
Use the Cantor tour from Section~\ref{sec:one} with unperturbed flow and a single word from Lemma~\ref{le:word}. Groups consist of indices on each plateau. Their sizes are at least $cn/k^p$ for the $k$ below. For any unit $\ell_1$ weights, a cardinal at an index of largest weight has weighted average of magnitude at least $1/k^p$ on the continuous nodes. Its coefficient sum implies a monomial with weighted gap $e^{-O(k)}$. On the discrete groups the same monomial changes by $O_m(k/\sqrt n)$. Homogenize to odd degree at most $pk+1$ using the constant coordinate, polarize and apply Lemma~\ref{le:coeff} to the weighted group means of
\[
 h\tanh(t\theta^\T(1,q_i)).
\]
This logit is available with unit rows. The odd coefficient bound gives $r_0=e^{-C k}$ for $n\ge e^{C' k}$. Taking $k$ a power of two comparable to a sufficiently small constant times $\log n$ and $B=\lceil e^k\rceil$ gives group error below $1/10$ and regret $\Omega(k^{p+1})$.

\smallhead{Two layers.}
Use the path in Section~\ref{sec:lower} with $\ell=1$ and unperturbed flow, and fix one discrete realization. Use the $M=2^s$ marker groups, each containing at least $cn/M$ rows. Take an \emph{odd} $D\ge s$ as small as possible. For any unit $\ell_1$ weights the degree-$D$ homogenized cardinal at an address of largest absolute weight has weighted average of magnitude at least $1/M$ when evaluated on $\zeta_j/(i/n)$ in marker group $j$. Indeed it vanishes on all other groups and $(i/n)^{-D}\ge1$ on that group. Its coefficient sum is at most $e^{O(s)}$. By \eqref{eq:discrete} the weighted average of some entry of $V_i^{\otimes D}$ still has magnitude at least $e^{-O(s)}$ if $\log n\ge C s$. Polarize and use \eqref{eq:read} with $v_0=0$. Reading the odd coefficient in $t$ gives
\[
 r_0=\exp(-C k s^2)=\exp(-O(s^{2+1/p})).
\]
Here only the common width-independent bound on the true logits enters the coefficient argument. Choose $B=2$ and $s$ a sufficiently small constant times $(\log n)^a$, rounded down. The group error condition holds. The resulting $\Omega(2^s)$ regret proves Theorem~\ref{th:regret}.

\smallhead{Difference from the storage question.}
The proof did not convert an arbitrary message into an online learner. It used causal features of a particular encoding, and convexification of a particular subfamily. By Carath\'eodory's theorem, the group averages of each desired finite mixture can be preserved with at most $M'+1$ constituents, since they lie in $\R^{M'}$. We may mix the individual witnesses directly, using the symmetric convex hull of their group averages in the separation step. This gives respective width bounds $O_m((\log n)^p)$ and $O_m(s 2^s)$ on the lower constructions. For comparison, at fixed finite width a standard parameter net of radius $c/n$ in the block norms already gives $O_m(W^2\log(2n))$ regret at depth two by the mixture argument and uniform Lipschitz control. At fixed width the two problems can have different precision costs.

\subsection{The third online rate}\label{sec:threeonline}
The same argument gives
\[
 \log(1+\mathcal R_3(n))=
 \Theta\left(\frac{\sqrt{\log n}}{(\log\log n)^{1/(2p)}}\right).
\]
For the upper bound use the products of Proposition~\ref{pr:threeupper} at $L=\log n$, with exact centers and no initial deletion as in the two-layer online construction. All added prefix variables can be formed from the input through the current row. Conditional on earlier blocks, the exact coefficient expansions with the source histories fixed have bounded weighted norm and truncation error $O(n^{-3})$. The number of blocks and features per block each have logarithm $O(\sqrt{\log n}/(\log\log n)^{1/(2p)})$, so the same coefficient nets suffice.

For the lower bound take $r$ large and \emph{odd} in the construction of Theorem~\ref{th:three}, use unperturbed flow and fix a single word. All estimates through the marker approximation are unchanged. Given any unit $\ell_1$ vector of group weights, take the subset monomial of an index of largest absolute weight. Its weighted average on the ideal marker groups is at least $1/M$ in magnitude since the factor $(i/n)^{-r}$ is at least one. The uniform marker approximation and $e^{O_m(S)}n^{-1/2}$ discretization error leave at least $1/(2M)$ when $\log n\ge C S$. Polarize and use the same reader at $v_0=0$, extracting $z^r u^{Dr}$ in the logit. The outer $\tanh$ coefficient is now of odd degree $r$. This gives support radius $r_0=\exp(-C S^2(\log S)^{1/p})$. Set $B=2$ and choose $S$ comparable to a sufficiently small multiple of $\sqrt{\log n}/(\log\log n)^{1/(2p)}$. Each group has at least $cn/M$ rows, so $n r_0^4/M$ tends to infinity. The preceding convexification and information argument gives $\Omega(M)$ regret with separate labels.

By the same convexity argument $O_m((M+1)r^4)$ channels suffice here. The width needed to achieve each online rate is open.

\section{A gap in prediction with four coordinates}\label{sec:pred}

The storage bound distinguishes many models at possibly tiny amplitudes. Does a single shared update ever exploit a second step at ordinary loss scales? Here we use binary symbols $\{-1,+1\}$ and write $q_i=i^{-1}\sum_{j\le i}x_j$ for the \emph{signed} mean. Log odds are in nats and losses in this section are in bits.

\begin{theorem}\label{th:pred}
For each $0<\gamma<1/2$, with $T=2$ and a sufficiently large finite $M_0=M_0(\gamma)$, there is a family of binary words of unbounded lengths and one fixed four-coordinate reader, using the same uniform-attention layer twice, with mean next-symbol loss at most $\gamma$ on every sufficiently long word of the family. For any finite $K_0$, every predictor whose log odds have the form $f(x_i,q_i)$, $K_0$-Lipschitz in the second argument for each symbol, has loss at least $1-\gamma$ on every sufficiently long such word. This includes any one-layer class at fixed bounds, with $K_0$ depending on those bounds. The predictor may be selected separately for each word.
\end{theorem}

\begin{proof}
Choose a large integer $R_0$ and a small positive rational $d_0$. Take $n$ along multiples that make all lengths integral and each marker a multiple of $2R_0$. Choose $b\in\{-1,+1\}$. The sequence has four regions.
\begin{enumerate}
\item $d_0^2 n$ copies of $b$, then as many of $-b$.
\item A marker of length $(1/2-d_0-d_0^2)n$.
\item $d_0 n$ copies of $-b$, then as many of $b$.
\item Another marker of the same length as the first, plus one continuation symbol for the final response.
\end{enumerate}
One marker uses alternating runs of $R_0$ identical symbols and the other alternates at every symbol. The first uses runs if $b=+1$. Phases are arbitrary. The cumulative signed sum is zero after each full region, before the final response. On either marker $|q_i|\le R_0/i$, and $\sum_{\rm markers}|q_i|=O_{d_0,R_0}(1)$.

At fixed symbol the binary loss is $1/\log 2$-Lipschitz in the log odds. Replacing $f(x_i,q_i)$ by $f(x_i,0)$ on the markers therefore costs at most $K_0\sum_{\rm markers}|q_i|/(n\log 2)$ in mean. The optimal constant per current symbol on the combined markers has limiting conditional entropy $H_2((1-1/R_0)/2)$, where $H_2$ is binary entropy in bits. Indeed the fraction of stays is $1-1/R_0$ on the runs and zero on the alternating marker, up to a bounded number of boundary corrections. Thus the lower limit of the loss is at least
\[
 (1-2d_0-2d_0^2) H_2((1-1/R_0)/2).
\]
The one-layer regularity follows from \eqref{eq:Z}, with the signed mean affinely determining both frequencies.

Now let $H_i=i^{-1}\sum_{j\le i}\tanh(q_j)$. During the first excursion the signed contribution multiplied by $b$ to $n^{-1}\sum \tanh(q_j)$ is between $d_0^2\tanh(1)$ and $2d_0^2\tanh(1)$. Markers contribute $o(1)$ even on partial intervals. During the second excursion the sign is reversed. The absolute partial symbol sum traces a triangle of area $d_0^2n^2$ in discrete summation, the row index is at most $(1/2+d_0)n$, and $|q_i|=O(d_0)$ there. The magnitude of this opposite contribution is at least
\[
 (1-O(d_0^2))d_0^2/(1/2+d_0).
\]
For small enough $d_0$ it exceeds $1.7d_0^2$, while $2\tanh(1)<1.53$. Thus throughout the markers, for sufficiently large $n$, $H_i$ has magnitude at least $c d_0^2$ and is positive on the runs and negative on the alternation.

Initialize $(x,0,0,0)$ and write the coordinates as $(x,S,r_+,r_-)$. In each of two unit steps keep $x$ unchanged and add
\[
 \tanh(\bar x),\qquad
 \tanh(A\bar S-2A\ind_{\{x<0\}}),\qquad
 \tanh(A\bar S-2A\ind_{\{x>0\}})
\]
to the last three coordinates, with bars denoting prefix means of the states before that step. The indicators are affine in $x$. Read log odds
\[
 V(r_+-r_--(1+\tanh(2A))x)
 =V x\big(\tanh(AH_i)-\tanh(AH_i-2A)-1\big).
\]
This is a bounded-parameter instance for sufficiently large fixed $M_0$ and $T=2$. The log odds have magnitude at most $V$, since the difference of the two ordered hyperbolic tangents lies in $[0,2]$. With large $A$ they approach $Vx$ on runs and $-Vx$ on alternation uniformly on markers. The piecewise rule predicts a stay on runs and a flip on alternation. It errs on at most a $1/R_0$ fraction of run rows plus at most two boundary rows in total.

Choose $V$ so the correctly signed loss at margin $V/2$ is below $\gamma/3$. Choose $R_0$ large and then $d_0$ small for the entropy lower bound to exceed $1-\gamma$ and for the remaining fraction $1/R_0+2d_0+2d_0^2$ times $\log_2(1+e^V)$ to be below $\gamma/2$. Finally choose $A$ large for the required margin and take $n$ sufficiently large. All choices of the reader are independent of $n$.
\end{proof}

\subsection{Independent markers with separate responses}\label{sec:iidmarkers}

In the shifted example a pair of adjacent inputs already carries useful
information. Equal neighbors are common inside a run and impossible on
the alternating marker. Outside run boundaries, the preceding pair
therefore predicts whether the next symbol will stay or flip. This
explains the strength of the two-symbol control below. To remove this
cue, we now change the experiment to the separate responses allowed in
Section~\ref{sec:online}.

Keep the two deterministic excursions with $b=+1$. Write $u=d_0^2 n$,
$v=d_0 n$ and $N=n/2-u-v$, taking integral lengths. Replace each marker
by $N$ independent fair signs, all $2N$ draws independent. There is no
continuation symbol. Set $y_i=x_i$ through row $n/2+u$, the midpoint of
the second excursion, and $y_i=-x_i$ afterwards. Thus identical input
suffixes have opposite responses on the two markers. A static context
rule uses one table of response probabilities indexed by the last $k$
inputs through $x_i$, padded on the left by negative signs. It may fit
the table in hindsight, but has no time index or label history.

\begin{theorem}[Independent markers]\label{th:iidmarkers}
For every $0<\gamma<1/2$ there are a rational $d_0>0$ and a fixed
four-coordinate reader of Theorem~\ref{th:pred}, with two identical
unit steps and sufficiently large finite $M_0$, with the following
property. For each fixed $K_0<\infty$ and each $k=k(n)\ge1$ with
$2^k=o(n)$, with probability tending to one along the admissible
lengths the reader has mean loss at most $\gamma$ and both comparison
classes have mean loss at least $1-\gamma$. The classes are all static
$k$-input context rules and all $f(x_i,q_i)$ log odds with the
$K_0$-Lipschitz restriction of Theorem~\ref{th:pred}. These conclusions
hold both on the two markers combined and on the entire stream.
\end{theorem}

\begin{proof}
First replace every random input by zero solely in the calculation of
$q_i$ and $H_i$. The excursions then give $H_i\ge c d_0^2$ on the first
marker and $H_i\le-c d_0^2$ on the second, by the triangle estimates
above. With probability tending to one the maximum absolute partial
sum of the random signs is at most $n^{2/3}$, by the maximal inequality
for independent centered sums. There is no perturbation before row
$2u+1$. Thereafter it changes each $q_i$ by at most $n^{2/3}/(2u)$
and each $H_i$ by at most the same amount since $\tanh$ is
$1$-Lipschitz. In particular $\max_{\rm markers}|q_i|=o(1)$.
Choose $V$ so loss at correct margin $V/2$ is below $\gamma/3$,
then $d_0$ small so $2N/n>1-\gamma/2$ and
$(1-2N/n)\log_2(1+e^V)<\gamma/2$. For sufficiently large fixed $A$
the reader achieves that margin throughout both markers on this event.

Let $E_k$ be the best static table's mean loss fitted on the two
markers only. It is their empirical conditional entropy. For
$1\le k\le u$ we have
\begin{equation}\label{eq:marker-context}
 1-\frac{k-1}{N}-\sqrt{\frac{2^k}{2N}}
 \ \le\ \E E_k\ \le\ \min\{1,N2^{-k}\}.
\end{equation}
For the lower bound keep only the $R=N-k+1$ whole windows in
each marker. Let $a_w,b_w$ count occurrences of word $w$ there.
A word's total optimal loss is at least
$a_w+b_w-|a_w-b_w|$ by the chord bound on binary entropy, since
the response is determined by its last sign and the marker.
Two distinct windows in a fair sequence agree with probability
$2^{-k}$ even when overlapping. For offset $h<k$ agreement fixes a
periodic string of length $k+h$ from its first $h$ bits. Counting
ordered pairs within and across markers thus gives
\[
 \E\sum_w(a_w-b_w)^2=2R(1-2^{-k}).
\]
Apply Cauchy--Schwarz and divide the total loss by $2N$.
For the upper bound only suffixes occurring on both markers can
contribute. Two boundary windows reaching back into their respective
excursions have opposite first signs for $k\le u$ and small $d_0$.
Any cross-marker pair with a whole window agrees with probability
$2^{-k}$. Each mixed suffix contributes at most its row count in bits,
at most twice its number of cross-marker pairs. This gives the upper
bound.

Since $0\le E_k\le1$, the lower estimate implies $E_k\to1$ in
probability when $2^k=o(n)$. In particular this holds for $E_1$.
For the second comparison class a simultaneous marker lower bound is
\[
 B_{K_0}=\max\left\{0,E_1-
 \frac{K_0}{2N\log 2}\sum_{\rm markers}|q_i|\right\},
\]
by replacing $q_i$ with zero as before. This converges to one in
probability as well. Multiplying both lower bounds by $2N/n$ gives
valid full-stream bounds by nonnegativity on the excursions.
\end{proof}

The context size restriction matters. If $2^k/n\to\infty$, the
marker oracle loss tends to zero in probability by
\eqref{eq:marker-context} applied to $\min(k,u)$ and monotonicity
under context refinement. For related limitations of high-order
empirical entropy see
\href{https://arxiv.org/abs/cs/0506056}{Gagie, \emph{Large Alphabets
and Incompressibility}}. Adaptation also changes the question. A clock
knowing the schedule solves this task. Even without a clock, start
with sign $+1$, predict that sign times $x_i$ with probability $1-1/n$,
and reset the sign to $x_i y_i$ after observing the response. There is
one incorrect sign, giving mean loss
$[\log_2 n-(n-1)\log_2(1-1/n)]/n$. The theorem does not separate
the reader from label-adaptive learners.

\smallhead{Separate-response check.}
We used $d_0=1/16$, $A=2048$ and $V=5$ with no training. The reader
fits $M_0=2048$ and $T=2$. The entries below are means over eight
independent pseudorandom realizations per length in bits per response.
The first five loss columns use only the combined markers. The final
two use all rows. Each $E_k$ fits one empirical table on both markers.
Here $B_{16}$ certifies a log-odds Lipschitz budget of 16, not every
choice of network norm bounds.

\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
 & \multicolumn{5}{c}{Markers} & \multicolumn{2}{c}{All rows}\\
\cmidrule(lr){2-6}\cmidrule(l){7-8}
$n$ & Tied & $B_{16}$ & $E_2$ & $E_8$ & $E_{16}$ & Tied & Adaptive\\
\midrule
$2^{18}$ & .00969 & .94728 & .99999 & .99917 & .74535 & .06393 & $7.42\,10^{-5}$\\
$2^{20}$ & .00969 & .97693 & 1.00000 & .99979 & .94543 & .03266 & $2.04\,10^{-5}$\\
$2^{22}$ & .00969 & .98420 & 1.00000 & .99995 & .98686 & .02434 & $5.59\,10^{-6}$\\
$2^{24}$ & .00969 & .99028 & 1.00000 & .99999 & .99674 & .02006 & $1.52\,10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}

All marker signs were correct in these 32 runs. Rounded values of
$1.00000$ need not equal one. At $2^{18}$ the worst full-stream
reader loss was $0.19374$ despite low marker loss. At $2^{24}$ the
mean full-stream certificate $(2N/n)B_{16}$ was $0.85876$ and the
best static 16-input table refitted on all rows averaged $0.88589$.
This experiment uses separate labels throughout. The shifted-word
comparison that follows retains its original responses.

\section{Finite checks}\label{sec:tests}

\subsection{Word experiment}
We tested the reader of Theorem~\ref{th:pred} with $d_0=1/32$, $R_0=64$, $V=5$ and $A=8192$. For each length we used both orientations and all eight offsets $16j$, $j=0,\ldots,7$, in the period-128 marker, and offset $j\bmod 2$ on the alternating one. The final symbol continues the last phase. These are 16 deliberate test words, with no training and no sampling claim. All rows count. Double precision evaluation of the two accumulated coordinates and the simplified formula agreed within $10^{-12}$ on log odds. We used sequential prefix sums and did not materialize dense attention matrices.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & Tied mean & Worst & Bound & Rounded & Online 1 & Online 2\\
\midrule
$2^{17}$ & .62946 & 3.43605 & .90446 & .92095 & .99834 & .11059\\
$2^{19}$ & .28957 & .31401 & .92764 & .93561 & .99824 & .11017\\
$2^{21}$ & .29017 & .30750 & .93345 & .93892 & .99822 & .11006\\
$2^{23}$ & .29021 & .30741 & .93490 & .93938 & .99821 & .11003\\
$2^{25}$ & .29022 & .30738 & .93526 & .93938 & .99821 & .11002\\
\bottomrule
\end{tabular}
\caption{Bits per response. Worst is the maximum tied loss. Bound is the minimum across words of the one-layer lower bound for 16-Lipschitz log odds. Rounded uses optimal empirical frequencies given current symbol and $q_i$ rounded to a multiple of $1/128$. Online 1 and 2 use the most recent one and two symbols, including the current symbol. Other columns are means. Numbers rounded to five decimals.}\label{ta:word}
\end{table}

The bound uses the exact empirical entropy given current symbol restricted to markers, multiplied by their fraction, minus $16\sum_{\rm markers}|q_i|/(n\log 2)$ and truncated at zero. It does not apply to the discontinuous rounded table. On the longest words matching the tied loss requires a log-odds Lipschitz constant of at least $87{,}556$ by this test. The tied reader uses large fixed weights. At $2^{17}$ one phase gave the wrong marker orientation on half the marker rows. For $n\ge2^{19}$ among these tests the recovered signs were correct at every marker row. These observations concern finite lengths and specified phases only.

Figure~\ref{fig:trace} shows why the failure occurs. Recomputing the two losses independently from array operations gave $3.43605$ and $0.22593$ bits per response for the short and long examples in that figure.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=11.7cm,y=1.05cm,font=\small]
\fill[navy!5] (.46973,-.8) rectangle (.53223,2.67);
\foreach \v in {1,2}{\draw[graytext!24] (0,\v) -- (1,\v) node[left,pos=0,text=graytext] {$\v$};}
\draw[graytext] (0,0) -- (1,0) node[left,pos=0,text=graytext] {$0$};
\foreach \t in {0,0.25,0.5,0.75,1}{\node[text=graytext] at (\t,-.91) {$\t$};}
\node[text=navy] at (.22,2.91) {Runs};
\node[text=navy] at (.77,2.91) {Alternation};
\node[text=graytext] at (.5,-1.37) {Fraction of input observed};

\draw[very thick,clay] plot coordinates {
(0.000000,0.00000)
(0.000122,0.09520)
(0.000244,0.19040)
(0.000366,0.28560)
(0.000488,0.38080)
(0.000610,0.47600)
(0.000732,0.57120)
(0.000854,0.66639)
(0.000977,0.76159)
(0.001099,0.84957)
(0.001221,0.92340)
(0.001343,0.98308)
(0.001465,1.02928)
(0.001587,1.06307)
(0.001709,1.08568)
(0.001831,1.09832)
(0.001953,1.10213)
(0.002930,1.20214)
(0.003906,1.27357)
(0.004883,1.32912)
(0.005859,1.37458)
(0.006836,1.41304)
(0.007812,1.44637)
(0.008789,1.47578)
(0.015625,1.61954)
(0.023438,1.72088)
(0.031250,1.79279)
(0.039062,1.84858)
(0.046875,1.89415)
(0.054688,1.93269)
(0.062500,1.96607)
(0.070312,1.99552)
(0.078125,2.02186)
(0.085938,2.04569)
(0.093750,2.06744)
(0.101562,2.08745)
(0.109375,2.10598)
(0.117188,2.12322)
(0.125000,2.13936)
(0.132812,2.15451)
(0.140625,2.16880)
(0.148438,2.18232)
(0.156250,2.19514)
(0.164062,2.20734)
(0.171875,2.21897)
(0.179688,2.23008)
(0.187500,2.24072)
(0.195312,2.25093)
(0.203125,2.26073)
(0.210938,2.27017)
(0.218750,2.27926)
(0.226562,2.28803)
(0.234375,2.29651)
(0.242188,2.30471)
(0.250000,2.31264)
(0.257812,2.32034)
(0.265625,2.32780)
(0.273438,2.33505)
(0.281250,2.34209)
(0.289062,2.34894)
(0.296875,2.35561)
(0.304688,2.36210)
(0.312500,2.36843)
(0.320312,2.37460)
(0.328125,2.38063)
(0.335938,2.38651)
(0.343750,2.39226)
(0.351562,2.39788)
(0.359375,2.40337)
(0.367188,2.40875)
(0.375000,2.41401)
(0.382812,2.41917)
(0.390625,2.42422)
(0.398438,2.42917)
(0.406250,2.43402)
(0.414062,2.43878)
(0.421875,2.44346)
(0.429688,2.44804)
(0.437500,2.45255)
(0.445312,2.45697)
(0.453125,2.46132)
(0.460938,2.46560)
(0.468750,2.46980)
(0.469727,2.47032)
(0.471024,2.46848)
(0.472321,2.46299)
(0.473618,2.45387)
(0.474915,2.44115)
(0.476212,2.42484)
(0.476562,2.41982)
(0.477509,2.40497)
(0.478806,2.38154)
(0.480103,2.35459)
(0.481400,2.32413)
(0.482697,2.29018)
(0.483994,2.25276)
(0.484375,2.24110)
(0.485291,2.21189)
(0.486588,2.16759)
(0.487885,2.11987)
(0.489182,2.06876)
(0.490479,2.01427)
(0.491776,1.95643)
(0.492188,1.93735)
(0.493073,1.89524)
(0.494370,1.83074)
(0.495667,1.76293)
(0.496964,1.69184)
(0.498260,1.61749)
(0.499557,1.53988)
(0.500000,1.51266)
(0.500854,1.45904)
(0.502151,1.37782)
(0.503448,1.30019)
(0.504745,1.22616)
(0.506042,1.15573)
(0.507339,1.08886)
(0.507812,1.06536)
(0.508636,1.02555)
(0.509933,0.96577)
(0.511230,0.90951)
(0.512527,0.85675)
(0.513824,0.80748)
(0.515121,0.76168)
(0.515625,0.74483)
(0.516418,0.71932)
(0.517715,0.68041)
(0.519012,0.64491)
(0.520309,0.61281)
(0.521606,0.58409)
(0.522903,0.55875)
(0.523438,0.54929)
(0.524200,0.53675)
(0.525497,0.51809)
(0.526794,0.50275)
(0.528091,0.49072)
(0.529388,0.48197)
(0.530685,0.47649)
(0.531250,0.47513)
(0.531982,0.47427)
(0.532227,0.47421)
(0.539062,0.47426)
(0.546875,0.47432)
(0.554688,0.47438)
(0.562500,0.47443)
(0.570312,0.47448)
(0.578125,0.47454)
(0.585938,0.47459)
(0.593750,0.47464)
(0.601562,0.47469)
(0.609375,0.47474)
(0.617188,0.47479)
(0.625000,0.47484)
(0.632812,0.47489)
(0.640625,0.47494)
(0.648438,0.47499)
(0.656250,0.47503)
(0.664062,0.47508)
(0.671875,0.47512)
(0.679688,0.47517)
(0.687500,0.47521)
(0.695312,0.47526)
(0.703125,0.47530)
(0.710938,0.47535)
(0.718750,0.47539)
(0.726562,0.47543)
(0.734375,0.47547)
(0.742188,0.47551)
(0.750000,0.47555)
(0.757812,0.47559)
(0.765625,0.47563)
(0.773438,0.47567)
(0.781250,0.47571)
(0.789062,0.47575)
(0.796875,0.47579)
(0.804688,0.47583)
(0.812500,0.47587)
(0.820312,0.47590)
(0.828125,0.47594)
(0.835938,0.47598)
(0.843750,0.47601)
(0.851562,0.47605)
(0.859375,0.47609)
(0.867188,0.47612)
(0.875000,0.47616)
(0.882812,0.47619)
(0.890625,0.47623)
(0.898438,0.47626)
(0.906250,0.47629)
(0.914062,0.47633)
(0.921875,0.47636)
(0.929688,0.47639)
(0.937500,0.47643)
(0.945312,0.47646)
(0.953125,0.47649)
(0.960938,0.47652)
(0.968750,0.47655)
(0.976562,0.47659)
(0.984375,0.47662)
(0.992188,0.47665)
(1.000000,0.47668)
};
\draw[very thick,pine,dashed] plot coordinates {
(0.000000,0.00000)
(0.000122,0.09520)
(0.000244,0.19040)
(0.000366,0.28560)
(0.000488,0.38080)
(0.000610,0.47600)
(0.000732,0.57120)
(0.000854,0.66639)
(0.000977,0.76159)
(0.001099,0.84989)
(0.001221,0.92406)
(0.001343,0.98406)
(0.001465,1.03056)
(0.001587,1.06464)
(0.001709,1.08749)
(0.001831,1.10035)
(0.001953,1.10436)
(0.002197,1.11171)
(0.002441,1.11829)
(0.002686,1.12424)
(0.002930,1.12968)
(0.003174,1.13468)
(0.003418,1.13931)
(0.003662,1.14362)
(0.007812,1.19097)
(0.015625,1.23429)
(0.023438,1.25963)
(0.031250,1.27761)
(0.039062,1.29155)
(0.046875,1.30295)
(0.054688,1.31258)
(0.062500,1.32093)
(0.070312,1.32829)
(0.078125,1.33487)
(0.085938,1.34083)
(0.093750,1.34627)
(0.101562,1.35127)
(0.109375,1.35590)
(0.117188,1.36022)
(0.125000,1.36425)
(0.132812,1.36804)
(0.140625,1.37161)
(0.148438,1.37499)
(0.156250,1.37820)
(0.164062,1.38125)
(0.171875,1.38415)
(0.179688,1.38693)
(0.187500,1.38959)
(0.195312,1.39214)
(0.203125,1.39459)
(0.210938,1.39695)
(0.218750,1.39923)
(0.226562,1.40142)
(0.234375,1.40354)
(0.242188,1.40559)
(0.250000,1.40757)
(0.257812,1.40949)
(0.265625,1.41136)
(0.273438,1.41317)
(0.281250,1.41493)
(0.289062,1.41665)
(0.296875,1.41831)
(0.304688,1.41994)
(0.312500,1.42152)
(0.320312,1.42306)
(0.328125,1.42457)
(0.335938,1.42604)
(0.343750,1.42748)
(0.351562,1.42888)
(0.359375,1.43025)
(0.367188,1.43160)
(0.375000,1.43291)
(0.382812,1.43420)
(0.390625,1.43546)
(0.398438,1.43670)
(0.406250,1.43792)
(0.414062,1.43911)
(0.421875,1.44027)
(0.429688,1.44142)
(0.437500,1.44255)
(0.445312,1.44365)
(0.453125,1.44474)
(0.460938,1.44581)
(0.468750,1.44686)
(0.469727,1.44699)
(0.471027,1.44515)
(0.472328,1.43963)
(0.473629,1.43047)
(0.474930,1.41769)
(0.476231,1.40129)
(0.476562,1.39653)
(0.477531,1.38131)
(0.478832,1.35775)
(0.480133,1.33065)
(0.481434,1.30002)
(0.482735,1.26588)
(0.484035,1.22825)
(0.484375,1.21786)
(0.485336,1.18715)
(0.486637,1.14260)
(0.487938,1.09461)
(0.489239,1.04322)
(0.490540,0.98842)
(0.491840,0.93025)
(0.492188,0.91416)
(0.493141,0.86872)
(0.494442,0.80386)
(0.495743,0.73567)
(0.497044,0.66418)
(0.498344,0.58940)
(0.499645,0.51136)
(0.500000,0.48951)
(0.500946,0.43007)
(0.502247,0.34884)
(0.503548,0.27124)
(0.504848,0.19727)
(0.506149,0.12691)
(0.507450,0.06014)
(0.507812,0.04217)
(0.508751,-0.00306)
(0.510052,-0.06271)
(0.511353,-0.11881)
(0.512653,-0.17140)
(0.513954,-0.22048)
(0.515255,-0.26607)
(0.515625,-0.27841)
(0.516556,-0.30820)
(0.517857,-0.34687)
(0.519157,-0.38210)
(0.520458,-0.41392)
(0.521759,-0.44233)
(0.523060,-0.46736)
(0.523438,-0.47399)
(0.524361,-0.48902)
(0.525661,-0.50732)
(0.526962,-0.52229)
(0.528263,-0.53393)
(0.529564,-0.54227)
(0.530865,-0.54733)
(0.531250,-0.54820)
(0.532166,-0.54911)
(0.532227,-0.54911)
(0.539062,-0.54910)
(0.546875,-0.54909)
(0.554688,-0.54907)
(0.562500,-0.54906)
(0.570312,-0.54905)
(0.578125,-0.54903)
(0.585938,-0.54902)
(0.593750,-0.54901)
(0.601562,-0.54899)
(0.609375,-0.54898)
(0.617188,-0.54897)
(0.625000,-0.54896)
(0.632812,-0.54894)
(0.640625,-0.54893)
(0.648438,-0.54892)
(0.656250,-0.54891)
(0.664062,-0.54890)
(0.671875,-0.54889)
(0.679688,-0.54887)
(0.687500,-0.54886)
(0.695312,-0.54885)
(0.703125,-0.54884)
(0.710938,-0.54883)
(0.718750,-0.54882)
(0.726562,-0.54881)
(0.734375,-0.54880)
(0.742188,-0.54879)
(0.750000,-0.54878)
(0.757812,-0.54877)
(0.765625,-0.54876)
(0.773438,-0.54875)
(0.781250,-0.54874)
(0.789062,-0.54873)
(0.796875,-0.54872)
(0.804688,-0.54871)
(0.812500,-0.54870)
(0.820312,-0.54869)
(0.828125,-0.54868)
(0.835938,-0.54867)
(0.843750,-0.54866)
(0.851562,-0.54865)
(0.859375,-0.54864)
(0.867188,-0.54864)
(0.875000,-0.54863)
(0.882812,-0.54862)
(0.890625,-0.54861)
(0.898438,-0.54860)
(0.906250,-0.54859)
(0.914062,-0.54858)
(0.921875,-0.54858)
(0.929688,-0.54857)
(0.937500,-0.54856)
(0.945312,-0.54855)
(0.953125,-0.54854)
(0.960938,-0.54854)
(0.968750,-0.54853)
(0.976562,-0.54852)
(0.984375,-0.54851)
(0.992188,-0.54850)
(1.000000,-0.54850)
};

\node[clay,anchor=west] at (.58,.82) {$n=2^{17}$, missed switch};
\node[pine,anchor=west] at (.58,-.28) {$n=2^{19}$, correct switch};
\end{tikzpicture}
\caption{A finite failure and its cause. The curves show $(d_0^2 n)^{-1}\sum_{j\le i}\tanh(q_j)$, which has the sign of $H_i$. For positive orientation at phase zero, positive imbalance within runs accumulates before the second excursion (shaded). At the shorter length that excursion cannot reverse the sign. At the longer length it can. Selected rows are joined by line segments.}\label{fig:trace}
\end{figure}

Both causal controls start with a half count per response in each context. We used a negative symbol as left padding and the log-gamma expression for the product of predictive probabilities, cross-checked against direct sequential evaluation at $2^{17}$. Two symbols suffice to detect alternation for these words with small loss. This predictor beats the tied one in mean at every tested length. The gap in Theorem~\ref{th:pred} concerns access to one normalized histogram. It gives no guarantee of superiority over short contexts or on natural text.

\subsection{A numerical test of the local products}
Initialize a scalar state to $x+0.1$ on binary inputs. Twice apply
\[
 z_i\gets z_i+\tfrac12\tanh(0.3 z_i+H_i),\qquad
 H_i=\frac{\sum_{j\le i}\exp(0.7z_i z_j)z_j}{\sum_{j\le i}\exp(0.7z_i z_j)}.
\]
Use $z_i$ as the positive logit, zero as the other, and average next-symbol losses in nats. After an alternating prefix of length $P$ starting negative, append an eight-symbol block and a negative final response. Blocks consist of four negatives then four positives, alternating symbols, opposite pairs repeated in runs of two, and one seeded random block. We kept the prefix exact and evaluated the block from its tagged product sums. The prefix's last response is retained separately. This isolates the local truncation error without testing rounding or multiple completed blocks.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$P$ & $K=0$ & $K=1$ & $K=2$ & $K=3$ & $K=4$\\
\midrule
32 & $2.28\,10^{-3}$ & $2.27\,10^{-4}$ & $3.72\,10^{-5}$ & $8.85\,10^{-6}$ & $2.06\,10^{-6}$\\
64 & $7.05\,10^{-4}$ & $3.80\,10^{-5}$ & $3.22\,10^{-6}$ & $3.83\,10^{-7}$ & $4.47\,10^{-8}$\\
128 & $1.98\,10^{-4}$ & $5.59\,10^{-6}$ & $2.41\,10^{-7}$ & $1.44\,10^{-8}$ & $8.40\,10^{-10}$\\
256 & $5.29\,10^{-5}$ & $7.63\,10^{-7}$ & $1.67\,10^{-8}$ & $4.99\,10^{-10}$ & $1.45\,10^{-11}$\\
\midrule
Products & 1 & 4 & 12 & 30 & 68\\
\bottomrule
\end{tabular}
\caption{Maximum absolute error across blocks, loss and derivative with respect to initial bias. Products count all formal monomials per tag through cost $K$.}\label{ta:jets}
\end{table}

The derivative used a complex step of $10^{-20}$. Dense replay agreed with a centered real difference of step $10^{-5}$ within $10^{-8}$ on this derivative. The table compares the complex-step implementations. In the 64 comparisons between consecutive orders across 16 cases, neither error increased. The product count recurrence also agreed with independent enumeration through degree nine for $m=2,3,4$. These are checks of the algebra. Even 68 real entries per tag greatly exceed the space for the eight raw symbols in this diagnostic.

\section{Related work and limits of the claims}

\smallhead{Causality and depth.}
Haviv et al.~\cite{haviv}, S\"alzer et al.~\cite{count} and Nowak et al.~\cite{nowak} study information from causal order, counting and composition. Work on induction heads and Markov prediction \cite{elhage,edel,raj,ek} already gives reasons to distinguish one and two layers. In particular Ekbote et al.\ construct two-layer predictors for Markov induction. Theorem~\ref{th:pred} instead isolates the case of precisely uniform attention, identical steps and no positions, with a nonstationary binary example. Weight sharing itself is established \cite{loop}. Width bottlenecks and norm-controlled depth separations are also studied \cite{wies,park}. We bound storage for all later losses and sequential regret under the specified norms. Changing how width affects an operator bound can change these questions.

\smallhead{Encoding the past.}
Streaming attention and attention coresets \cite{chen,liberty} allow later queries on given keys and values. Here each hidden state, including its first embedding, can be chosen after erasure. Polynomial sufficient statistics \cite{pass} motivate our one-layer upper bound. The quantitative issue is whether the cost of the statistics is forced on genuine words. The companion analysis \cite{previous} for the same bounded residual family at unrestricted depth obtains $\log(1+\cost)=\Theta(\min(\log(2n),\sqrt L))$ on a finite alphabet using small trees. Its lower bound varies the number of layers. The present two-layer exponent is strictly smaller for every fixed alphabet. The exact one-layer binary refinement uses the short-interval exponential-sum inequality of Erd\'elyi, Khodjasteh and Viola, as detailed in Section~\ref{sec:shortbinary}.

\smallhead{Approximation and representation.}
The balance between local order and subdivision has a close precedent in path representations for linear controlled differential equations \cite{flp}. Counting symmetric monomials by partitions is well established in approximation on point clouds \cite{bach}. Tree descriptions and iterated node features occur in message passing \cite{boker}. Analytic neurons can separate measures \cite{amir}, and polynomial approximation via $\tanh$ expansions has quantitative precedents \cite{deryck}. Sharing a representation across tasks raises distinct information and realizability questions in tensor analysis \cite{gao}. The present lower proof must put the requisite features and transition couplings on one chain of prefixes, and preserve an explicit signal through the attention denominator. No abstract tensor rank bound substitutes for this step.

\smallhead{Prediction with side information.}
Competition with strategies, entropy methods, log-loss regret and sequential side information appear in \cite{han,vovk,bfr,bk}. The mixture and information arguments in Section~\ref{sec:online} are standard. The work for this family is to construct a causal feature system of the required size and, in the opposite direction, a fixed design on which the attainable group means contain a cube. There is no general identification of the metric entropy of parameters with the message length of data.

\smallhead{Open questions.}
At one layer and $m>2$, removing or justifying the logarithmic precision loss in Proposition~\ref{pr:rays} remains open. With shifted labels the programmed path can itself be expensive to predict. The companion analysis \cite{shifted} bounds this different regret by $O((\log n)^3)$ even at unrestricted depth under the original entry bound, precluding a direct transfer of the supervised two-layer converse. We also ask whether an intermediate width law closes the gap near $L^a$. The least widths achieving the supervised rates remain open. A parallel working version of \cite{previous} proposes the storage hierarchy for all fixed depths using iterated logarithms. Its prediction-independent three-layer rate coincides with ours. Our proof uses a separate construction and also gives a supervised regret law. The small-record estimates exclude unbounded score scales, arbitrary position channels and general normalization near zero variance. Quantization may destroy the small signals used in the converse. A practical learner would have to beat compact online counts and trained sequence models on held-out data at matched cost. The finite tests here do not do so.

\end{document}